\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The cost of transverse heat currents on the two-dimensional KMP cylinder}}
\date{December 29, 2026}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\title[Transverse heat currents on the KMP cylinder]{The cost of transverse heat currents on the two-dimensional KMP cylinder}
\makeatletter
\@ifclassloaded{amsart}{%
  \author{Ian D'Ambrosio}
  \let\nth@setauthors\@setauthors
  \def\@setauthors{\nth@setauthors
    {\par\nobreak\smallskip\centering\normalfont\small Nth Research Collective\par}}
}{%
  \author{Ian D'Ambrosio\\ Nth Research Collective}
}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdfauthor={Ian D'Ambrosio}}}{}}
\makeatother
\begin{document}
\begin{abstract}
How unlikely is a heat current around a cylinder when the current between
the baths has its Fourier value? In 2016 P\'erez-Espigares, Garrido and
Hurtado studied this geometry using weak additivity. For the stationary
Kipnis--Marchioro--Presutti model with exponential pooling baths, we find
zero cost at the conventional speed for every transverse current.
This holds in both orders of the large-size and long-time limits.
Weak additivity instead predicts a positive cost for each nonzero
transverse current at the Fourier longitudinal current.
At the macroscopic level, the mixing bound of Bertini and collaborators
already gives zero long-time cost. We estimate the microscopic probability.
For a fixed small neighborhood of a nonzero transverse current, the
negative log probability has order $\sqrt{Nt\log N}$ on an $N$ by $N$
cylinder, uniformly for microscopic times $t\geq\tau_0N^2$ with $\tau_0>0$.
Our construction uses a rare concentration of energy that travels repeatedly
around the cylinder. Unbounded energies allow this mechanism and prevent
exponential tightness at speed $t$.
\end{abstract}
\maketitle

\section{The cost of a current around the cylinder}

One unit of energy that goes once around a column contributes $N$ units
to the sum of the signed vertical transfers. It can do this again without
another withdrawal from a bath. For example, on a column of four sites,
the route $0,1,2,3,0$ contributes four, not zero. The last transfer
crosses the periodic seam in the positive direction. The question is
how much energy can follow such a route when every exchange splits
the energy at random.

\subsection{The process and the observation}
Each site of $\{1,\ldots,N\}\times(\Z/N\Z)$, $N\geq3$, holds a
nonnegative energy. Each nearest-neighbor bond has an independent
rate-one Poisson clock. At a ring, the two sites pool their energies.
One takes a uniform fraction of the pool and the other takes the rest.
Each site on the left or right face has one more rate-one clock.
At a ring it pools its energy with a fresh exponential variable of mean
$T_L>0$ or $T_R>0$, respectively. It keeps a uniform fraction and
returns the rest to the bath. All fresh choices are independent.

Orient bonds to the right and upwards, including the seam.
An internal transfer is the energy lost by the tail, with its sign.
At the left face count the energy gained by the site. At the right face
count the energy lost by the site. Write $Q_x(t)$ and $Q_y(t)$ for the
sums of horizontal and vertical transfers up to time $t$.
We allow either convention for $Q_x$: include both faces or omit both.
Set
\[
  \mathcal J_{N,t}=\frac{(Q_x(t),Q_y(t))}{Nt},\qquad
  J_* = \frac{T_L-T_R}{2},\qquad
  E_{N,t}=\{ |\mathcal J_{N,t}-(J_*,b)|<\varepsilon\}.
\]
Here $|\cdot|$ is Euclidean length. Unless stated otherwise the initial
law is stationary. We call the Poisson dynamics the continuous clock.
For the fixed-count clock we use a fixed number of updates. In that case
choose independently and uniformly among the $\Lambda=2N^2+N$ bonds
and contacts at each of $\lfloor\Lambda t\rfloor$ steps.

\begin{theorem}\label{thm:order}
For either clock and either horizontal convention, fix $b\ne0$,
$0<\varepsilon<|b|$ and $\tau_0>0$. For all sufficiently large $N$
and all $t\geq\tau_0N^2$,
\begin{equation}\label{eq:order}
 c\sqrt{Nt\log N}\leq -\log\Prob(E_{N,t})\leq C\sqrt{Nt\log N}.
\end{equation}
The positive constants and the size threshold depend only on the two
temperatures and the three fixed parameters.
For each such $N,t$, both bounds also hold with changed constants
conditional on the initial energies outside a set of stationary
probability $o(1)$ as $N\to\infty$, uniformly in $t$.
The exceptional set can depend on $t$.
\end{theorem}

For example, take $T_L=2$, $T_R=1$, $b=1$ and $\varepsilon=1/4$.
At $t=N^2$ the cost of this ball about $(1/2,1)$ has order
$N^{3/2}\sqrt{\log N}$ rather than $N^2$. We give no leading constant
or numerical threshold for the onset of this behavior.

\begin{corollary}\label{cor:zero}
Fix $b\in\R$ and $\varepsilon>0$. Define
\[
 F(N,\tau)=(\tau N^2)^{-1}\log\Prob(E_{N,\tau N^2}).
\]
Then
\[
 \lim_{\tau\to\infty}\lim_{N\to\infty}F(N,\tau)
 =\lim_{N\to\infty}\lim_{\tau\to\infty}F(N,\tau)=0.
\]
Both values remain zero as $\varepsilon\downarrow0$.
\end{corollary}

\begin{proof}
Choose $b'\ne0$ within $\varepsilon/2$ of $b$. A ball of radius
$0<\eta<\min(\varepsilon/2,|b'|)$ about $(J_*,b')$ lies inside the
specified ball. The upper cost bound gives
$0\geq F(N,\tau)\geq-C\sqrt{\log N/(\tau N)}$.
For fixed $\tau>0$ use $\tau_0=\tau$. For the reverse order use
$\tau_0=1$ and fix any sufficiently large $N$ before taking the time limit.
\end{proof}

Every compact set misses some ball on this unbounded line of centers.
The same estimate on that ball rules out exponential tightness at speed
$t$ as $N$ grows at fixed $\tau>0$. At fixed $N$, take a transverse
interval beyond the projection of the compact set. Section~2 gives
the same conclusion as $t$ grows: the construction costs $O_N(\sqrt t)$
and its relative transverse error from old energy tends to zero.

\subsection{What weak additivity predicts}
P\'erez-Espigares, Garrido and Hurtado \cite{WAP} propose two hypotheses:
``the dominant paths responsible for a given current fluctuation are
indeed time-independent'' and ``the relevant fields exhibit structure
only along the gradient direction''. Note~69 in \cite{WAP} allows an initial
transient and says that they expect cost minimization at least for
moderate deviations. They also discuss possible symmetry breaking.
We test the cost prediction for arbitrarily small \emph{fixed}
transverse currents, not for currents that shrink with $N$.

We use the standard exponential pooling interpretation of the baths
in their two-dimensional KMP example, as in \cite[eqs.~(15)--(16)]{Bath}.
The observable in \cite[eq.~(3)]{WAP} averages the current over space
and macroscopic time. A transfer of energy $h$ moves mass $h/N^2$
through distance $1/N$ in the rescaled lattice. Its contribution to
the average is $h/(N^3\tau)=h/(Nt)$. The proposed speed $N^2\tau$
is $t$. We compare with this prediction, without identifying either
clock with the implementation of their simulations.
The authors report numerical support for weak additivity, including for
two-dimensional KMP \cite{WAP}. Our bounds do not specify the system
size at which the asymptotic behavior becomes visible.

Under the two hypotheses, conservation makes the horizontal current
$q$ constant. The transverse current $j(x)$ can vary with $x$.
For diffusivity $1/2$ and mobility $r^2$, the proposed cost at $(q,b')$
is the infimum of
\begin{equation}\label{eq:weak}
 A=\frac12\int_0^1\frac{(q+r'/2)^2+j^2}{r^2}\,dx,
 \qquad \int_0^1 j\,dx=b',
\end{equation}
over positive absolutely continuous profiles $r$ with end values
$T_L,T_R$ and integrable $j$ with the stated mean.
The infimum stays positive throughout a small closed ball about
$(J_*,b)$ when $b\ne0$. Indeed, put $g=(r'+2q)/r$.
Then $\|g\|_2\leq\sqrt{8A}$. Solving $r'=gr-2q$ gives
\[
 r(x)=T_L e^{\int_0^x g}-2q\int_0^x e^{\int_s^x g}\,ds,
 \qquad \max r\leq(T_L+2|q|)e^{\sqrt{8A}}.
\]
Cauchy--Schwarz gives $|b'|\leq\sqrt{2A}\max r$. For a ball of
radius $\varepsilon<|b|/2$, either $A\geq1$ or
\[
 A\geq\frac{b^2e^{-2\sqrt8}}{8(T_L+2|J_*|+2\varepsilon)^2}.
\]
At the center the linear temperature and $j=b$ give an upper bound
of order $b^2$. Thus weak additivity predicts a positive cost at speed
$t$ for the whole ball. Corollary~\ref{cor:zero} gives zero for that same
ball. This contradicts the weak additivity prediction for the specified
model. The prediction is a hypothesis, not a rigorous large-deviation theorem.
The coefficients have simple microscopic interpretations. The mean
transfer is half the energy difference. For independent exponential
energies of mean $r$, the mean squared transfer in Section~3 is
$(2-1+2)r^2/3=r^2$.

\subsection{Related work}
Kipnis, Marchioro and Presutti introduced the energy exchange model
in one dimension \cite{KMP}. Bodineau and Derrida proposed an additivity
principle for currents through one-dimensional systems \cite{BD}.
Tiz\'on-Escamilla and collaborators \cite{Driven} study symmetry breaking
in current fluctuations in a periodic driven system without boundary baths.
For current fluctuations, Bertini, De Sole,
Gabrielli, Jona-Lasinio and Landim \cite[Section~4]{Field} distinguish
time-dependent histories from stationary competitors. They prescribe
the time-averaged current field. Here we prescribe only its spatial mean.
Their mixing bound \cite[(4.6)--(4.7)]{Field} already separates the
long-time macroscopic cost from the weak additivity prediction.
At the Fourier current it gives zero cost for every transverse mean
(see Theorem~\ref{thm:slab} and the argument below it).
It gives neither a microscopic probability estimate nor a construction
at a fixed period.

Garrido, Hurtado and Tiz\'on-Escamilla \cite{GHT} compute current
tails under weak additivity for the same slab and transport coefficients.
Shpielberg and Akkermans \cite{Stab} study the stability of stationary
profiles. Zarfaty and Meerson \cite{ZM} study traveling waves for large
currents on a ring. Here the discrepancy occurs even for arbitrarily
small fixed nonzero transverse currents. Heydecker \cite{Heydecker}
studies empirical densities on an equilibrium torus without baths.
Our slab construction uses his moving concentration. Goel
\cite[Theorem~2(3)]{Goel} constructs shrinking droplets in a three-dimensional
tube with a periodic axis. For KMP they give zero cost for every axial
current at every period. In a separate tube with reservoirs at the ends,
Goel obtains the one-dimensional axial cost at every period
\cite[Theorem~2(4)(b)]{Goel}. Our slab combines reservoirs in one direction
with circulation in another. We prescribe both currents at once.

A density history
alone does not determine the current around the cylinder: adding a
constant transverse current leaves the continuity equation unchanged.
We estimate the joint current probability with two baths and measure
the cost that disappears at speed $t$.

The quadratic prediction nevertheless agrees with Section~9.
Fix $q=J_*$ and let $b'\to0$. For fixed $r$ the best choice is
$j=b'r^2/\int_0^1 r^2$ by Cauchy--Schwarz. For $A=O((b')^2)$
the formula above for $r$ gives uniform convergence to the linear
profile $U$, since $\|g\|_1=O(|b'|)$. Thus the minimum transverse term
is asymptotic to $(b')^2/(2\int_0^1 U^2)$, and $r=U$ attains this
bound with zero longitudinal cost. Set $t=\tau N^2$ and
$v=\tau\int_0^1 U^2$. For a transfer $z a_N$ on a scale
$N^2\ll a_N\ll N^{8/3}$, put $b'=z a_N/(Nt)$.
Multiplying the quadratic term by $t$ gives
$(a_N^2/N^4)z^2/(2v)$. This compares coefficients only: Section~9
estimates the transverse marginal, not a joint moderate deviation.

\subsection{Where the logarithm enters}
To supply transverse transfer $a=|b|Nt$, we take energy of order $H$
from a bath and move it roughly $a/H$ times. Specifying the next bond
and a sufficiently accurate split costs order $\log N$ per move.
Balancing $H$ against $(a/H)\log N$ gives the upper bound on cost.
The crucial point is that the split accuracy need not improve with the
number of laps. What matters at each site is its last departure.

The converse must cover paths with no prescribed order of moves.
The bound on the time integral of squared energies in
Lemma~\ref{lem:green} gives a cost lower bound of order $\sqrt{Nt}$
with the martingale estimate. To gain the factor $\sqrt{\log N}$,
we improve that estimate for energies below a cutoff. This controls the ordinary
part of the current. For concentrations we count how far energy can
travel, not how often it crosses a bond. Repeated crossings in opposite
directions cancel. Section~4 controls the contribution below the cutoff.
Section~5 bounds displacement over a short interval. Section~6 controls
how much energy survives from earlier intervals. Section~7 combines
these estimates to finish the proof of Theorem~\ref{thm:order}.

\subsection{How the scale and geometry matter}
At $t=\tau N^2$ a fixed transverse current requires a transfer of order
$N^3$. What happens for smaller transfers? Sections 8 and 9 show that
the transverse component alone has a quadratic cost on scales strictly
between $N^2$ and $N^{8/3}$. For transfers of order $N^p$ with
$8/3<p\le3$, the cost exponent drops from the quadratic prediction
$2p-4$ to $p/2$ (Theorem~\ref{thm:crossover}). Thus the failure at fixed
current does not rule out Gaussian moderate deviations.

On a fixed graph, a current measurement detects this repeated transport
precisely when its weights have nonzero signed sum around some internal
cycle (Theorem~\ref{thm:cycles}). Even the smooth macroscopic action
admits a moving concentration. In a slab its long-time infimum depends
only on the longitudinal current (Theorem~\ref{thm:slab}). In two and
three dimensions, stationary fields cannot approach that infimum for
nonzero transverse current.

\section{Producing the current}\label{sec:produce}
\subsection{Stationarity and ordinary fluctuations}
Write $X_i$ for the energy at site $i$ and $T=\max(T_L,T_R)$.
The stationary law $\pi$ is the same for both clocks. It lies above
the product of exponentials of mean $\min(T_L,T_R)$ and below
the product of exponentials of mean $T$ in coordinatewise stochastic
order. To see this, use the same uniform fractions for both systems
and scale the same mean-one exponential by the appropriate temperature.
Each update preserves order. At equal temperatures the product law
is invariant under each update, since two independent exponentials
of the same mean split their sum uniformly conditional on that sum.

Start from zero $k$ updates in the past, using one two-sided sequence
of independent choices. At time zero the state increases with $k$ and
each expectation is at most $T$. Its finite limit has the asserted
domination. Shifting the sequence gives invariance. For uniqueness,
couple two starts by the same choices. Write $d$ for the vector of
initial absolute differences. Let $P$ be the uniform average over
updates of the maps that replace both endpoints by their average
or halve the value at a contact, leaving other entries unchanged.
The expected vector after one step is bounded by $Pd$ entrywise:
use the triangle inequality and the mean split fraction $1/2$.
This matrix describes a walk that can die at a contact. From every site
it has positive probability of dying within $N+1$ steps. For fixed $N$
the minimum of these probabilities is positive. Iteration gives convergence
of coupled differences to zero in probability, first for fixed starts and
then by conditioning for arbitrary initial laws. This forces uniqueness
by testing bounded Lipschitz functions. An independent Poisson count of
mean $\Lambda t$ tends to infinity in probability as $t\to\infty$,
so the same argument works in continuous time.

Start three chains at zero with the same choices. In the two comparison
chains set both baths to the smaller and larger temperatures respectively.
Order persists in the limits from the past. By uniqueness the two
comparison limits have the corresponding product laws.

The stationary means solve the discrete harmonic equation with bath
values at $x=0,N+1$. The preceding contraction gives uniqueness, so
the mean at column $x$ is $T_L+(T_R-T_L)x/(N+1)$.
For estimates from a deterministic start with $\max X_i\leq B$, $B\geq T$,
the first and second moments remain at most $B$ and $2B^2$.
Indeed for fixed choices and fractions each energy is a nonnegative
linear combination of initial energies and fresh bath draws.
Replacing the initial values by independent exponentials of mean $B$
increases both moments by monotonicity and Jensen's inequality.
Raising both baths to $B$ then gives the invariant product law.
For stationary starts we can use $B=T$ by domination.

Let $Q_{\rm all}$ include both faces. The conditional mean increment of
$(Q_{\rm all},Q_y)$ per choice is $(NJ_*,0)/\Lambda$: the half-differences
of neighboring energies telescope. The unconditional second moment of
each increment is at most $CB^2$, since the pool bounds its magnitude.
Orthogonality of centered increments gives a second moment at most
$CB^2 k$ about the mean after $k$ choices. Conditioning on the Poisson
count and adding the variance of the conditional mean gives $CB^2N^2t$
in continuous time. Write $S=\sum_i X_i$ and $W=\sum_i x_i X_i$,
where $x_i$ is the column. With $\Delta$ denoting final minus initial,
\begin{equation}\label{eq:endpoints}
 Q_{\rm int}=\frac{N-1}{N+1}Q_{\rm all}+\frac{2\Delta W}{N+1}-\Delta S .
\end{equation}
Indeed an internal rightward transfer adds its value to $W$ alone
among these two state variables. A left input adds its value to both,
and a right output subtracts $N$ times its value from $W$ and its value
from $S$. The endpoint correction has expected magnitude at most $CBN^2$.

\subsection{A sequence of final transfers}
Fix the parameters of Theorem~\ref{thm:order}. Put
\[
 a=|b|Nt,\qquad m=\left\lfloor\sqrt{a/\log N}\right\rfloor,
 \qquad H=a/m,\qquad l=m+1.
\]
Reserve the last $l$ choices, or the last $l/\Lambda$ units of time
and require exactly $l$ rings there. The latter event costs at most $l$
in negative log probability since $l!\leq l^l$. The reserve fits since
$l/(\Lambda t)=o(1)$ uniformly in the stated range. It leaves the
preceding process unchanged.

Fix $0<\delta<1/8$. Specify a left contact and then $m$ consecutive
vertical bonds starting there, each in the direction of $b$ around
the column. Require a bath draw $R\in[H,(1+\delta)H]$ and retention
of at least $1-\delta$ of the pool. At every vertical exchange send
at least $1-\delta/N$ of the pool forward. Independence bounds the
total cost by
\begin{align*}
 &l+l\log\Lambda+H/T_L-\log(1-e^{-\delta H/T_L})
       -\log\delta+m\log(N/\delta)\\
 &\hspace{25mm}\leq C_\delta\sqrt{a\log N}.
\end{align*}

Follow only the retained part $P$ of the fresh draw. Linearity permits
this even when its path meets earlier deposits. At each departure at
most $\delta P/N$ stays behind. Apart from the current site, every
site holds either zero or the residue of its last departure. Thus the
current site holds at least $(1-\delta)P$ before each move. Its net
forward transfer is this holding minus the new residue. Summing gives
a contribution in the requested direction between
$(1-2\delta)(1-\delta)a$ and $(1+\delta)a$, however many laps occur.

Take $B=T$ in stationarity or $B=4T\log N$ for starts bounded by this
value. The latter set has $\pi$-probability at least $1-N^{-2}$ by
product domination. Conditional on the specified final choices and
restrictions, the old column mass has expectation at most $NB$ just
before injection. Its absolute contribution to the vertical sum is
at most $m$ times that mass. Relative to $a$ the expected error is
at most $NB/H=o(1)$. The contact changes $Q_{\rm all}$ by at most
$R$ plus the old site energy in absolute value, negligible on scale $Nt$.

For the preceding process the centered standard deviations divided by
$Nt$ are $O(B/\sqrt t)$. The expected endpoint error on this scale
is $O(BN/t)$. The missing time and rounding change the normalized
horizontal drift by $O((l+1)/(\Lambda t))$, and the factor in
\eqref{eq:endpoints} tends to one. All these errors vanish uniformly.
Choose $3\delta |b|<\varepsilon/4$. Markov's inequality now gives
conditional probability tending to one for $E_{N,t}$. This proves
the upper cost bound in \eqref{eq:order}, including for the stated
deterministic starts.

\section{How long can energy stay concentrated?}\label{sec:green}
We now work in continuous time from stationarity. Write $V=N^2$ and
\[
 I(h)=\int_0^t\sum_i\min(X_i(s),h)^2\,ds.
\]
The rate of squared transverse transfers is at most a constant times
$\sum_i X_i^2$. We first bound its integral without any cutoff.
The inverse Laplacian turns the linear drift of the energies into
the desired sum of squares. We need a strict bound on the quadratic
correction from each jump, including those at the baths.

\begin{lemma}\label{lem:green}
Let $N\geq4$, $u\geq N^{4/3}$ and $Vt\leq C_0u^3$.
For each $d>0$, there are constants $c,C>0$ depending only on
$d,C_0$ and the temperatures such that for all $a>0$,
\begin{align}
 \Prob\{I(\infty)>Cu^3\}&\leq C e^{-du},\label{eq:green}\\
 \Prob\{\sup_{s\leq t}|Q_y(s)|\geq a\}
 &\leq C e^{-du}+2\exp\{-c\min(a^2/u^3,a/u)\}
 .\label{eq:rough}
\end{align}
\end{lemma}

\subsection{A crossing estimate}
For each possible ring, let $j$ depend on the history just before it
and on the new random marks. Write $\mathcal R$ for summation over
the clocks and integration over their fresh marks, with the past fixed.
Each rate is one. Suppose $|j|\leq K$. Write
\[
 M_s=\sum_{r\leq s}j_r-\int_0^s\mathcal R j\,dr,
 \qquad V_s=\int_0^s\mathcal R(j^2)\,dr,
\]
where the sum runs over rings. For $z,v>0$,
\begin{equation}\label{eq:cross}
 \Prob\{\exists s\leq t:M_s\geq z,\ V_s\leq v\}
 \leq \exp\{-c\min(z/K,z^2/v)\}.
\end{equation}
Indeed the exponential
\[
 \exp\left\{\lambda M_s-
 \int_0^s\mathcal R(e^{\lambda j}-1-\lambda j)\,dr\right\}
\]
starts at one. Its derivative between rings equals its negative value
times $\mathcal R(e^{\lambda j}-1)$. At a ring it gains its previous
value times $e^{\lambda j}-1$. The two terms cancel in expectation
after stopping at any upper level. To justify the cancellation, the
expected sum of a bounded predictable integrand over rings equals the
expected integral of its rate. This follows for past-measurable step
coefficients times functions of the marks by independent increments,
then for bounded predictable functions by the monotone class argument.
The stopped integrand uses the value before the ring, including at exit.
Fatou's lemma as the level increases gives expectation at most one at
any bounded stopping time. For $0\leq\lambda K\leq1$ the correction
is at most $C\lambda^2 V_s$ by Taylor's formula. Stop at the first
crossing of $z$ or at $t$. Since $V_s$ increases, taking
$\lambda=\min(1/K,z/(2Cv))$ proves \eqref{eq:cross}.

\subsection{The grounded Laplacian}
Let $b_e$ be the incidence vector of edge $e$, positive at the head,
with exterior coordinates deleted. Include contacts. Set
\[
 A=\sum_e b_e b_e^\top,\qquad G=A^{-1},\qquad R_e=b_e^\top G b_e.
\]
The form $f^\top Af$ sums squared differences with zero exterior values.
It is positive definite since every site connects to the exterior.
We claim
\begin{equation}\label{eq:resistance}
 R_e\leq 3/5,\qquad \|Gb_e\|_\infty\leq 3/5.
\end{equation}
Join the two exterior faces into a single column of zero values.
This gives a torus with periods $N+1,N$. Besides the edge itself,
the two adjacent squares give two edge-disjoint three-step paths
between its ends. Each path contributes at least $(b_e^\top f)^2/3$
by Cauchy--Schwarz. Edges within the zero column cost nothing.
Thus $f^\top Af\geq(5/3)(b_e^\top f)^2$. Take $f=Gb_e$.

For an internal edge the boundary values on the two interior faces
sum to zero, by summing $Af=b_e$ over all sites. The extrema therefore
straddle zero. Averaging away from the poles places the maximum at
the positive pole or ground, and the minimum at the negative pole or
ground. The pole values thus bound the absolute values by their
difference $R_e$. Indeed a zero maximum propagates by averaging along
any internal path to its first pole. This cannot be the negative pole
since $Af\ge0$ at a maximum. Reverse signs for a zero minimum.
For a contact there is only one pole and ground. This proves
\eqref{eq:resistance}. The minimum principle also gives $G_{ij}\geq0$.
The row sum at column $x$ is $x(N+1-x)/2$ by substitution.

We also use $\max_{ij}G_{ij}+\max_e\|Gb_e\|_2^2\leq C\log N$.
Indeed the orthonormal modes and eigenvalues of $A$ are
\begin{align*}
 &\sqrt{\frac{2}{N(N+1)}}\sin\frac{\pi p x}{N+1}\,e^{2\pi\mathrm i q y/N},\\
 &4\sin^2\frac{\pi p}{2(N+1)}+4\sin^2\frac{\pi q}{N},
 \qquad 1\leq p\leq N,\quad -N/2<q\leq N/2.
\end{align*}
Odd extension in $x$ and geometric sums give orthogonality, and
substitution gives the eigenvalues. For $r^2=p^2+q^2$ the eigenvalue
is comparable to $r^2/N^2$. Each mode has size $O(1/N)$ and edge
difference $O(r/N^2)$, including at ground. In the spectral sums for
$G_{ii}$ and $\|Gb_e\|_2^2$, each term is thus $O(r^{-2})$.
Grouping by $\max(p,|q|)$ gives the logarithm. Cauchy--Schwarz for
the positive form $G$ bounds its other entries.

\begin{proof}[Proof of Lemma~\ref{lem:green}]
Put $\mu=\E_\pi X$, $Z=X-\mu$ and $D=Z^\top GZ$.
For a deterministic vector $w$, except on a set of probability
at most $e^{-2du}$,
\begin{equation}\label{eq:linear}
 \sum_i |w_i Z_i|\leq C_d(\|w\|_1+u\|w\|_\infty).
\end{equation}
For $w\ne0$ apply exponential Markov to $\sum_i|w_i|X_i$ at
$1/(2T\|w\|_\infty)$. Product domination bounds the log moment by
$\|w\|_1/\|w\|_\infty$, since $-\log(1-s)\leq2s$ for $0\leq s\leq1/2$.
Also $\mu_i\leq T$. The same bound holds at every fixed update number.
The Poisson count is independent of the embedded chain and has mean
$\Lambda t=O(u^3)$. Thus a union bound over all updates through $t$
and polynomially many vectors costs at most $Ce^{-du}$ in probability.

Use the coordinate vectors and $Gb_e$, noting that
$\|Gb_e\|_1\leq CN\sqrt{\log N}\leq Cu$. Stop if any $X_i$ or
$|b_e^\top GZ|$ exceeds $Cu$. This happens by time $t$ with probability
at most $Ce^{-du}$. At time zero use the all-ones vector and rows of $G$
in \eqref{eq:linear}. Outside the same order of exceptional probability,
\[
 D(0)\leq C(V+u)(N^2+u\log N)\leq C'u^3,
\]
since $N^4\leq u^3$ and $N^2\log N\leq Cu^2$.
Stop also when the integral of $\sum_i X_i^2$ reaches $Lu^3$,
with $L$ a constant local to this proof, chosen last.

For signed transfer $J$ on $e$ the change of $D$ is
$2J b_e^\top GZ+R_eJ^2$. The energy drift is $-AZ/2$, by subtracting
the stationary mean equations. With incoming energies $x,y$ the mean
square transfer is
\[
 \int_0^1(s(x+y)-y)^2\,ds=(x^2-xy+y^2)/3.
\]
At a contact average this formula over the bath exponential as well.
Each site has four incident edges. By \eqref{eq:resistance}, the
quadratic correction uses at most $4/5$ of each site square. Thus
\begin{equation}\label{eq:drift}
 \mathcal R(\Delta D)\leq-\|Z\|_2^2+\tfrac45\sum_i X_i^2+CV
 \leq-\tfrac1{10}\sum_i X_i^2+CV,
\end{equation}
where $2\mu_i X_i\leq X_i^2/10+10T^2$.

This drift uses the full bath law. For the martingale keep only
marks with bath draw at most $Hu$, keeping every internal update.
Write $M$ for the compensated sum of these retained changes of $D$
up to the stops. The probability of any discarded ring is at most
$2Nt e^{-Hu/T}$. In its absence, at each stopped time $s$,
\[
 D(s)-D(0)=M_s+\int_0^s\mathcal R(\Delta D)\,dr
 -\int_0^s\mathcal R(\Delta D\,\mathbf1_{\rm discarded})\,dr.
\]
Before a contact with bath draw $B$, the incoming bounds give
$|\Delta D|\leq C(u+B)^2$. Integration against the exponential density
bounds the last integral in absolute value by
$C_H Nt(1+u^2)e^{-Hu/T}$. Choose $H$ large enough that this is bounded
and the discarded-ring probability is at most $Ce^{-du}$.

For retained rings, including the exit ring,
$|\Delta D|\leq C_Hu|J|\leq C'_Hu^2$. Keep the first inequality when
estimating the integrated squared rate. The mean square transfer formula
bounds that integral by
\[
 C_Hu^2\left(Vt+Lu^3\right)\leq C_H(C_0+L)u^5.
\]
If the integral reaches $Lu^3$ without the preceding exceptions,
nonnegativity of $D$ and \eqref{eq:drift} imply $M_s\geq(L/10-C)u^3$.
For large $L$, \eqref{eq:cross} bounds this probability by
$\exp(-c_H Lu)$. Choose $L$ so that $c_H L\geq d$. This proves
\eqref{eq:green}. Until the same stops the transverse current has zero
drift, jumps bounded by $Cu$ and integrated squared rate at most $CLu^3$.
Apply \eqref{eq:cross} to each sign to obtain \eqref{eq:rough}.
\end{proof}

\section{Occupation below a high cutoff}

The estimate for $I(\infty)$ allows one site of energy $u$ to stay
hot for time $u$. We now separate that possibility from the contribution
of smaller energies. The key is to compare two cutoffs. At the larger
cutoff the jump correction still costs only four fifths of the occupation.
At the smaller cutoff we can afford to discard the largest transfers.

\begin{lemma}\label{lem:cap}
Start in stationarity. Suppose $u\ge N^{3/2}$ and $t\le u^2/N$. Put
\[
 \ell=\log N,\qquad L=N^{1/25},\qquad h=uL^{-1/100}.
\]
For all sufficiently large $N$,
\[
 \Prob\{I(h)>Cu^3\ell^{-5}\}\le Ce^{-cu}.
\]
\end{lemma}

\begin{proof}
We will prove the comparison
\begin{equation}\label{eq:iterate}
 I(v)\le 0.88 I(k)+Cu^3\ell^{-10},\qquad
 h\le v\le uL^{-1/200},\quad k=v\ell^{40},
\end{equation}
for each fixed $v$ outside an event of probability at most $Ce^{-cu}$.
We allow exceptions of this size throughout. In particular, by
\eqref{eq:green} and \eqref{eq:linear} we can impose
\[
 I(\infty)\le Cu^3,\qquad \max_i X_i\le Cu,\qquad
 \sum_i X_i\le C(V+u)
\]
throughout the observation period. In probability estimates stop at the
first violation, including its jump. All time integrals below run from
zero to $t$ unless otherwise indicated.

\subsection*{The slowly varying part}
We will damp the heat equation on the time scale $s=\ell^{24}$.
To control the error from damping, set
\[
 M=(1+sA)^{-1},\qquad B=GM.
\]
We first show that
\begin{equation}\label{eq:smooth}
 \int Z^\top MZ\,dr\le Cu^3/\sqrt s.
\end{equation}
For each incidence column $b$ we need only
\[
 \|Bb\|_\infty\le C/\sqrt s,\qquad \|Bb\|_2^2\le C\ell.
\]
Indeed the normalized sine and periodic Fourier modes have eigenvalues
for $A$ given by
\[
 \lambda_{pq}=4\sin^2\frac{\pi p}{2(N+1)}+4\sin^2\frac{\pi q}{N},
 \qquad 1\le p\le N,\quad -N/2<q\le N/2.
\]
On $m=\max(p,|q|)$ there are at most $Cm$ modes and
$\lambda_{pq}\asymp m^2/N^2$. Each mode has size at most $C/N$.
Its edge difference is at most $Cm/N^2$, also at a grounded endpoint,
by the mean value theorem. Thus the coefficients of $Bb$ have size
at most $C/[m(1+sm^2/N^2)]$. Summing their contributions at a site
gives $C N^{-1}\sum_{m=1}^N(1+sm^2/N^2)^{-1}\le C'/\sqrt s$.
Summing their squares gives the second bound.

By \eqref{eq:linear}, uniformly over edges and ring times,
\[
 |b^\top BZ|\le C(N\sqrt\ell+u/\sqrt s)\le C'u/\sqrt s.
\]
Include this condition in the stops. Since $0\le B\le G$ as forms
and $|G_{ij}|\le\sqrt{G_{ii}G_{jj}}\le C\ell$, the initial value of
$Z^\top BZ$ is at most $C\ell(V+u)^2=o(u^3/\sqrt s)$.
Its drift is $-Z^\top MZ$ plus the rate of $J^2 b^\top Bb$.
The latter integrates to at most $C(I(\infty)+Nt)/\sqrt s$ since
$b^\top Bb\le 2\|Bb\|_\infty$.

As in Lemma~\ref{lem:green}, discard bath draws above a fixed large
multiple of $u$ from the noise. The omitted compensator is exponentially
small by the same quadratic tail integral. The retained changes have size
at most $Cu|J|/\sqrt s\le C'u^2/\sqrt s$ and integrated squared rate
at most $Cu^5/s$. Apply \eqref{eq:cross} at $u^3/\sqrt s$ and use
nonnegativity of the terminal form to get \eqref{eq:smooth}.

\subsection*{Separating the transfers}
Split the noise in
\[
 dZ=-AZ\,dr/2+dM_g+dM_b
\]
by the following rule. On each edge start a counter $w$ at zero at
each integer time. Retain a transfer if both incoming energies are at
most $k$ and $w<k$ immediately before the ring. Include the fresh bath
draw in this test. Add $|J|$ to $w$ only on retained rings, so $w\le2k$.
The retained and rejected sums of $bJ$, each minus its own compensator,
define $M_g$ and $M_b$, respectively. We claim that the total variation
in spatial one-norm satisfies
\begin{equation}\label{eq:reject}
 \int\|dM_b\|_1\le Cu^3/k.
\end{equation}

For nonnegative marks bounded by $D_*$, their sum is at most twice
its compensator plus $D_*u$ except with probability $e^{-u}$.
Indeed use the exponential compensator at $1/D_*$ and
$e^x-1\le2x$ on $[0,1]$.
For incoming energies $x,y$ with $\max(x,y)>k$ we have
$|J|\le x+y\le 2(x^2+y^2)/k$. Thus the absolute transfer compensator
for these marks is at most $C(I(\infty)+Nt)/k$. For the actual sum
exclude the rare large bath draws as above and use $D_*=Cu$.
The extra $Cu^2$ fits in \eqref{eq:reject} since $k\le u$ for large $N$.

It remains to count edge intervals where $w$ reaches $k$.
Within each interval let $a$ be the elapsed time and consider $e^{-a}w^2$.
The time derivative cancels the $w^2$ term in
$2w|J|\le w^2+J^2$ because the edge rate is one.
Thus the drift is at most twice the edge rate of $J^2$.
Sum across edges and intervals, saving each terminal value before
resetting the counter. Include the last partial interval.
Jumps have size at most $Ck|J|\le C'k^2$ on retained rings.
The integrated squared rate is at most $Ck^2u^3$.
By \eqref{eq:cross} at $u^3$, the sum of terminal values is at most
$Cu^3$. Each crossing contributes at least $e^{-1}k^2$.
After a crossing the compensator of rejected small absolute transfers
is at most $k$ for the rest of that interval. The nonnegative mark
bound with $D_*=k$ controls their sum too. Since $\|b\|_1\le2$,
this proves \eqref{eq:reject}.

\subsection*{The contraction}
Put $H=A+s^{-1}\mathrm{Id}$ and $P_r=\exp(-rH/2)$. Define
\[
 Y(r)=\int_0^r P_{r-z}\,dM_g(z).
\]
The walk with generator $-H/2$ dies at the boundary and at extra rate
$1/(2s)$. Thus row and column sums of $P_r$ are at most $e^{-r/(2s)}$.
For $j\le r\le j+1$ we have $P_r\le e^3 P_{j+1}$ entrywise, by
requiring no further jump or death. On one edge in one unit interval
the retained scalar noise has variation at most $2k+k$, including
compensation. A unit interval of lags meets at most two such intervals
apart from endpoints. Using half-open intervals and the four edges per
site gives
\[
 \|Y(r)\|_\infty\le Ck\sum_{j\ge0}e^{-(j+1)/(2s)}\le C'sk.
\]
At a retained jump the change of $Y^\top H^{-1}Y$ is
$2JY_-^\top H^{-1}b+J^2b^\top H^{-1}b$. In the drift the linear
term cancels the contribution of the compensator in $dM_g$.
The damping contributes $-\|Y\|_2^2$. Thus the drift is at most
\[
 -\|Y\|_2^2+\tfrac45\sum_i\min(X_i,k)^2+CN.
\]
Indeed $H^{-1}\le G$ as forms. On retained rings the incoming energies
equal their capped values. The split law therefore gives the same
quadratic correction as in \eqref{eq:drift} with capped squares, using
\eqref{eq:resistance}. The bath squares have bounded means.
The row sums of $H^{-1}=\frac12\int_0^\infty P_r\,dr$ are at most $s$.
Consequently the jumps of the form have size at most
$Cs^2 k|J|\le Cs^2k^2$ and integrated squared rate at most $Cs^4k^2u^3$.
Since $k/u\le L^{-1/200}\ell^{40}$ decays faster than any inverse
power of $\ell$, both exponents in \eqref{eq:cross} at $u^3\ell^{-10}$
are at least $cu$. Starting from $Y(0)=0$ gives
\[
 \int\|Y\|_2^2\,dr\le\tfrac45 I(k)+CNt+u^3\ell^{-10}.
\]

Variation of constants gives, with convolution from time zero,
\[
 X(r)=Y(r)+\mu+P_rZ(0)+(P*dM_b)(r)+(P*Z)(r)/(2s).
\]
The integrated squared norms of the mean and initial terms are at most
$CVt$ and $s\|Z(0)\|_2^2\le Csu(V+u)$, both $o(u^3\ell^{-10})$.
In each eigenmode the kernel $P_r/(2s)$ has mass
$q=(1+s\lambda)^{-1}$. Weighted Cauchy--Schwarz followed by time
integration bounds the squared integral norm of the output by $q^2$
times that of the input. Since $q^2\le q$, \eqref{eq:smooth} bounds
the last term's integrated square by $Cu^3/\sqrt s$.
By column sums and \eqref{eq:reject}, the rejected convolution has
integrated one-norm at most $Csu^3/k$. After capping absolute values
at $v$, its integrated square is at most $Csvu^3/k=Cu^3\ell^{-16}$.

The map $x\mapsto\min(|x|,v)$ is subadditive. Separate $Y$ by
$(x+y)^2\le1.1x^2+11y^2$ and apply Cauchy--Schwarz to the four
remaining terms. This gives \eqref{eq:iterate} since $1.1(4/5)=0.88$.
Starting at $h$, iterate $n=\lceil100\log\ell\rceil$ times.
The cutoff grows by $\ell^{40n}<L^{1/200}$ for large $N$.
The errors sum geometrically and $0.88^n I(\infty)\le Cu^3\ell^{-5}$.
The union of the exceptional events still has probability at most
$Ce^{-cu}$ after decreasing $c$.
\end{proof}

\section{How far can a unit of energy travel?}

Barraquand and Casini describe KMP on $\mathbb Z$ by a random walk
in a random environment and study several walkers in that environment
\cite[Proposition~2.5 and Section~2.4]{BC}. Here we track vertical
displacement on the cylinder up to absorption at a bath.

Fix the ring times, edges and split fractions. Call these the environment.
Follow one unit of energy by a walker. At a bulk ring incident to its
site, the walker chooses an endpoint according to the new fractions.
At a bath contact it dies with the discarded fraction. Freeze its
displacement at death. A new input starts after the contact, with weight
equal to the retained part of the bath draw.

By induction over rings the surviving mass at each site equals the
conditional probability of finding the walker there. At a vertical ring
the conditional mean step equals the contribution of this unit to the
signed transfer. Thus its contribution to $Q_y$ is the conditional mean
vertical displacement, counting every winding around the cylinder.
We need to bound the probability of an environment that carries an
appreciable fraction of a unit far in one direction.

\subsection{Many walkers in the same environment}
The powers below separate three estimates. The cost of making many
walkers follow the same route must dominate the error from random
splits. We choose the walker count and smoothing parameter so that
the accumulated Taylor error has order at most $L^{0.775}$.
We then test displacements of at least $\lceil L^{0.85}\rceil$.
Section 7 can afford this threshold because Section 6 gives a larger
power, $L^{0.94}$, in the exponential moment for persistent energy.

First unwrap the periodic coordinate to $\Z$, with independent clocks
on the resulting strip, and omit the baths. Recall $L=N^{1/25}$.
Start $n=\lfloor L^{0.60}\rfloor$ walkers at one site at height zero.
They choose independently given the environment. We claim that for
$a=L^{0.45}$ and integers $d\ge1$,
writing $y_i(s)$ for walker $i$'s height,
\begin{equation}\label{eq:simultaneous}
 \Prob\{\exists s\in[0,L]:\min_i y_i(s)\ge d\}
 \le e^{CL^{0.775}}(1+n/a)^{-d/2}.
\end{equation}
Here the probability includes the environment. Reflection gives the same
bound for downward motion.

Let $m_i$ count walkers at height $i$ and $M_i=\sum_{j\le i}m_j$.
To detect motion across many cuts at once, use
\[
 F=\prod_{i\in\Z}\left(\frac{a+n\mathbf1_{\{i\ge0\}}}{a+M_i}\right)^{1/2}.
\]
Initially $F=1$. Only finitely many factors differ from one.
Horizontal rings leave $F$ unchanged. A ring across cut $i$, between
heights $i$ and $i+1$, changes only $M_i$. Let $p,q$ count walkers at
the lower and upper endpoints before the ring. Write $W=a+M_i$ and
$f(z)=\sqrt{W/(W+z)}$. The multiplier of $F$ is $f(K-p)$, where
$K$ given the new lower fraction $v$ is binomial with parameters
$p+q,v$. Replacing $K$ by its conditional mean in the expected
multiplier costs at most
\[
 C(p+q)\sqrt{1+n/a}\,a^{-2}.
\]
Indeed $f''(z)=3\sqrt W/(4(W+z)^{5/2})$ and $W+z\ge a$ throughout
the Taylor expansion. Each walker enters two vertical pairs, so the
total error in the generator divided by $F$ is $O(L^{-0.225})$.

For the mean term, convexity gives
$f(y-x)-f(-x)\le f(y)-1$ for $x,y\ge0$ in range.
Apply this with $x=(1-v)p$ and $y=vq$. On either ray the function
$r\mapsto f(\pm r)-1$ is superadditive for $r\ge0$ in range,
since its derivative increases. We can therefore combine all lower
counts at this cut, and likewise all upper counts. The mean contribution
at the cut to the generator divided by $F$ is at most
\begin{align*}
 &\int_0^1\big[f(-v m_i)+f(v m_{i+1})-2\big] \,dv\\
 &\qquad=H(a+M_{i-1},a+M_i)-H(a+M_i,a+M_{i+1}),\\
 &\hspace{35mm} H(s,t)=\frac{\sqrt t-\sqrt s}{\sqrt t+\sqrt s}.
\end{align*}
Here we used uniform splitting and
$\int_0^1 f(vz)\,dv=2\sqrt W/(\sqrt W+\sqrt{W+z})$.
The differences telescope over the cuts.

It follows that $e^{-CL^{-0.225}r}F(r)$ is a nonnegative local
supermartingale. Stop at the first common success or at $L$, whichever
comes first. One can first stop after a bounded number of incident
rings and pass by Fatou since their total rate is at most $4n$.
At success the factors for cuts $0,\ldots,d-1$ all equal
$\sqrt{1+n/a}$ and every other factor is at least one. This proves
\eqref{eq:simultaneous}.

\subsection{A local displacement bound}
Set $R=\lfloor N^{0.70}\rfloor$ and $D=\lceil L^{0.85}\rceil$.
Divide each coordinate into intervals of lengths between $R$ and $2R$
by absorbing the remainder in the last interval. Call their products
tiles. For a tile $A$ enlarge each side outwards by $3R$, clipping at
the physical boundaries. The enlargement lifts injectively to the strip
since $8R+2<N$ for large $N$. Keep the internal bulk bonds of the
enlargement and omit the baths.

On an interval of length at most $L$, let $Z_A$ be the greatest integer
$d\in[0,R]$ with the following property. For some starting site in $A$,
starting time in the interval and choice of sign, the conditional
probability of reaching displacement $d$ in that direction by the end
is at least $N^{-12}$. Set $Z_A=R$ if more than $N^5$ local rings occur.
Write $Z'_A=Z_A\mathbf1_{\{Z_A\ge D\}}$.

\begin{lemma}\label{lem:displacement}
For an interval starting at a stopping time $\sigma$ and ending within
$L$ time units, even at a random end,
\begin{equation}\label{eq:tiles}
 \E\left[\exp\left(c_1\ell\sum_A Z'_A\right)\mid\mathcal F_\sigma\right]
 \le 1+\exp(-c_2D\ell),
\end{equation}
where $\mathcal F_\sigma$ is the history through $\sigma$. Use only
rings strictly after $\sigma$. If no path from $A$ along successively
later rings makes more than $R$ moves, each unit starting there contributes
at most $D+2+Z'_A$ in absolute value to the transverse current on the
remaining interval.
\end{lemma}

\begin{proof}
First take a deterministic interval. A path of $R$ moves from $A$ has
probability at most
\begin{equation}\label{eq:path}
 |A|4^R L^R/R!\le e^{-cR\ell}.
\end{equation}
For each prescribed sequence the expected number of ordered ring tuples
is at most the simplex volume $L^R/R!$. This follows by integrating
the rate of the last ring against the count of earlier tuples, also for
repeated edges. The bound holds with $2L$ in place of $L$ and with all
$N^2$ starting sites. The local ring count has mean $O(R^2L)$, so its
probability of exceeding $N^5$ is at most $e^{-cN^5}$ by the Poisson
exponential moment at one.

Outside these two exceptions, extend the local environment independently
to the strip. No walk from $A$ can reach an artificial boundary.
For each starting site it suffices to test the interval start and times
immediately after local rings, since the remaining sequence is constant
between rings. If a test succeeds at distance $d\ge D$, some ring time
has conditional probability at least $N^{-18}$ of a first hit there.
Indeed there are at most $N^5$ choices. The $n$ copies then have
conditional probability at least $N^{-18n}$ of common success.

The $k$th local ring is a stopping time for the extended strip process.
Its future clocks and fractions are fresh. Integrate the conditional
lower bound over good environments where the test succeeds.
Dropping these restrictions on the common success side only increases
its probability. Apply \eqref{eq:simultaneous} over the next $L$ units.
Summing over sites, signs and at most $N^5+1$ starts gives, for $D\le d\le R$,
\[
 \Prob\{Z_A\ge d\}\le e^{-cd\ell}.
\]
Indeed $\log(1+n/a)\sim0.006\ell$ and $L^{0.775}+n\ell=o(D\ell)$.

The enlarged tiles have bounded overlap degree since the side lengths
of the original tiles are at least $R$. Color them greedily with a
constant number $k$ of colors so each color has disjoint enlargements.
Within each color the variables are independent. For $kc_1<c/2$,
summing the tail gives
$\E e^{kc_1\ell Z'_A}\le1+Ce^{-cD\ell/2}$.
H\"older's inequality over colors gives \eqref{eq:tiles} since there
are $O(N^{0.60})$ tiles. Fresh increments give the conditional bound
at $\sigma$ for the full length $L$. Shortening the interval cannot
increase any $Z_A$.

Finally, even if a path makes exactly $R$ moves, the margin still
suffices. Couple the physical walk to the local walk until death.
For $Z_A<R$, the probability of exceeding $Z_A$ in absolute displacement
at any time is at most $2N^{-12}$. The absolute displacement never
exceeds $R$, so its conditional mean is at most $Z_A+2RN^{-12}$.
For $Z_A=R$ use the deterministic bound $R$ directly.
\end{proof}

\section{Persistence of old energy}

The walker tracks the descendants of a given input. To detect a hot
site we ask the reverse question. How much of one input can still
reach a given output after time $L$?

Start at a deterministic time, which we take as zero. Call the energy
present then old. To follow only old energy, set all subsequent bath
draws to zero but keep the losses at contacts. Each output at time $r$
is now a linear combination of the initial energies. Its coefficients
depend only on the environment.

\subsection{One output}
Apply the transposed updates backwards from the unit vector at the
output. This gives the vector of coefficients after reverse time $r$.
Reflection of ring times about $r/2$ preserves the marked Poisson law,
since conditional on the counts the times are ordered uniform samples.
Write $p$ for the vector evolving in reverse time. A bulk update replaces
$x,y$ by two copies of $vx+(1-v)y$, with $v$ uniform on $[0,1]$.
A contact replaces $x$ by $vx$. Thus $p$ stays in the unit cube and
its maximum cannot increase.

Consider
\[
 \Phi(p)=\prod_i(1-p_i/2)^{-1/2}.
\]
For a bulk update set $\alpha=1-x/2$, $\beta=1-y/2$ and
$d=v\alpha+(1-v)\beta$. The multiplier $W=\sqrt{\alpha\beta}/d$
has $\E W^2=1$ by integrating $\alpha\beta/d^2$ over $v$, also when
$\alpha=\beta$. Since $d\le1$,
\[
 1-\E W=\tfrac12\E(W-1)^2
 \ge\tfrac12\E(\sqrt{\alpha\beta}-d)^2
 \ge\tfrac12\operatorname{Var}(d)=(x-y)^2/96.
\]
At a contact $W^2=(1-x/2)/(1-vx/2)$, so
$1-W\ge(1-W^2)/2\ge(1-v)x/4$. Since $x\ge x^2$ on the unit interval,
the generator satisfies
\[
 \mathcal L\Phi\le-c\Phi\,p^\top A p.
\]
By Cauchy--Schwarz in the $A$ inner product,
$p_i^2\le G_{ii}p^\top A p\le C\ell p^\top A p$.
For $0<q\le1$, stop when the maximum falls below $q$.
Up to this stop $e^{cq^2 r/\ell}\Phi(p(r))$ is a supermartingale
for a sufficiently small $c$. Both factors are bounded on finite
intervals for fixed $N$. Since $\Phi\ge1$, we obtain
\begin{equation}\label{eq:old}
 \Prob\{\max_i p_i(r)\ge q\}\le\Phi(p(0))e^{-crq^2/\ell}.
\end{equation}
The initial factor is $\sqrt2$ for one output.

For all outputs throughout $[L,2L]$, the probability that any coefficient
reaches $q$ is at most
\begin{equation}\label{eq:all-old}
 CN^2(1+L)e^{-cLq^2/\ell}.
\end{equation}
Indeed test all sites at $L$, then only the sites changed at each ring.
To compute the expected number of successful ring tests, integrate over
the time and mark of one inserted ring on each edge. This identity follows
by singling out one of $n$ Poisson points in the unordered density and
using $n/n!=1/(n-1)!$. The inserted terminal update affects at most two
outputs. For either output its transpose starts the remaining reverse
evolution with at most two nonzero coordinates, so $\Phi(p(0))\le2$.
Apply \eqref{eq:old} to the independent earlier rings and sum.

\subsection{A test for each tile}
Return to the assumptions of Lemma~\ref{lem:cap}. Except with probability
$Ce^{-cu}$, the energy in every enlarged tile at every time up to $t$
is at most $C_*u$ for a fixed large $C_*$. Indeed \eqref{eq:linear}
applies to each tile indicator since $R^2=o(u)$. There are only
polynomially many tiles in $u$. Set
\[
 q=\frac{h}{2C_*u}.
\]
In a window consisting of a block of length $L$ and a second block of
length at most $L$, use only the bonds within each enlarged tile and
keep its physical contacts. Test whether any output in the original
tile during the second block has an old coefficient at least $q$.
Here old refers to the start of the first block. Let $U$ count the
tiles that pass this test.

\begin{lemma}\label{lem:persistence}
For a deterministic window,
\begin{equation}\label{eq:persistence}
 \E\exp(L^{0.94}U)\le1+\exp(-cL^{0.98}/\ell).
\end{equation}
If no chronological path in the window makes $R$ moves and the initial
tile mass bound holds on the enlargements, a failed test bounds the
old energy at every tested output by $h/2$.
\end{lemma}

\begin{proof}
Each backward dependency reverses to a chronological path. In the absence
of an $R$-step path, no dependency from the tile reaches the artificial
boundary. Thus the local coefficients agree with the full ones, with
zero coefficients outside the enlargement. A failed test bounds the
old contribution by $q C_*u=h/2$.

For a single tile, \eqref{eq:all-old} and \eqref{eq:path} bound the
success probability by
\[
 CN^2(1+L)e^{-cLq^2/\ell}+e^{-cR\ell}
 \le e^{-c'L^{0.98}/\ell}.
\]
We use the path exception here only for comparison. Its probability
need not be as small as $e^{-cu}$. The local tests themselves depend
only on their own enlargements. Use the $k$ colors from
Lemma~\ref{lem:displacement}. At parameter $kL^{0.94}$ each indicator
has exponential moment at most
$1+\exp(kL^{0.94}-c'L^{0.98}/\ell)$.
Independence within colors and H\"older's inequality across colors give
\eqref{eq:persistence}, since $L^{0.04}/\ell\to\infty$ and the number
of tiles grows only polynomially in $N$.
\end{proof}

\section{The transverse current over the full interval}

\begin{proposition}\label{prop:sharp}
In stationarity, for all sufficiently large $N$, $u\ge N^{3/2}$ and
$t\le u^2/N$, the continuous clock satisfies
\begin{equation}\label{eq:sharp}
 \Prob\{|Q_y(t)|>Cu^2/\ell\}\le Ce^{-cu}.
\end{equation}
\end{proposition}

\begin{proof}
Call a site hot when its energy exceeds $h=uL^{-1/100}$.
We mark the sources that can feed hot sites. The displacement estimate
controls the current from those sources. For the rest we use the capped
occupation estimate. The marks depend on the future, so we must count
how many different lists of marks can occur.

All exceptions below have probability at most $Ce^{-cu}$ unless stated
otherwise. In particular we impose the bounds for $I(\infty)$, $I(h)$
and the mass in each enlarged tile from Lemmas~\ref{lem:green}
and~\ref{lem:cap} and the discussion before Lemma~\ref{lem:persistence}.

\subsection*{Which blocks can contain a hot site?}
Divide $[0,t]$ into blocks of length $L$, shortening the last if needed.
Let $\mathcal W$ consist of blocks receiving more than $h/8$ in bath
draws before splitting. At fixed sufficiently small $\theta>0$, the
logarithm of the exponential moment of the total draws per block is at most
$2NL((1-\theta T)^{-1}-1)$ by conditioning on the Poisson count.
Since $NL=o(h)$, the tail at $z\ge h/8$ is at most $e^{-cz}$.
Thus every block receives at most $Cu$ and $|\mathcal W|\le Cu/h$
outside our exceptions. Indeed, by independence the probability of
at least $m=\lceil Cu/h\rceil$ such blocks is at most
$(2+t)^m e^{-cmh}$, and $\log(2+t)=o(h)$ uniformly in the stated range.

Fix a deterministic proposal for $\mathcal W$ within this bound.
We do not condition on its correctness. The logarithm of the number of
proposals is $O((1+u/h)\log(2+t))=o(u)$. Call the first block,
each proposed block and its successor special. For each other block $j$,
accept it as a candidate if the total energy at the start of block $j-1$
is at least $h/2$. Stop accepting after $\lfloor uN^4\rfloor$ candidates.
This decision is known at the start of the two-block window $j-1,j$.

For the correct proposal the limit on candidates does not bind.
Except for $j=2$ and $j-2\in\mathcal W$, each qualifying $j$ gives a
distinct full block $j-2$ ending with energy at least $h/2$.
The total energy throughout that block was at least $3h/8$ since only
bath draws can increase it. Cauchy--Schwarz charges at least
$cLh^2/N^2$ to $I(\infty)$ per such block. Thus the count is at most
\[
 1+|\mathcal W|+Cu^3N^2/(Lh^2)=o(uN^4).
\]
Select all special blocks and candidates. An unselected block contains
no hot site, since its two-block window starts below $h/2$ and receives
at most $h/4$.

\subsection*{Counting rare windows and cutting long paths}
For disjoint successive trials chosen at their starts, suppose each
outcome $Y$ satisfies $\E(e^{\theta Y}\mid\text{past})\le1+\delta$.
If there are at most $m$ trials, then
\[
 \Prob\Big\{\sum Y\ge z\Big\}\le \exp(-\theta z+m\delta).
\]
Multiply the factors $e^{\theta Y}/(1+\delta)$ and use factors one for
missing trials. Iterated conditioning bounds the mean product by one.
In each application below, $m\le CuN^5$ and $\delta$ decays faster than every inverse power
of $N$. Thus $m\delta=o(u)$ even for superpolynomial $t$.

Separate candidate windows by the parity of $j$ to obtain disjoint trials.
For the indicator of an $R$-step path, \eqref{eq:path} permits
$\theta=cR\ell/2$ with $\delta=e^{-cR\ell/2}$.
For the number $U_j$ of successful tile tests use \eqref{eq:persistence}
at $\theta=L^{0.94}$. Fresh increments at each start give both
conditional estimates. Hence
\begin{gather*}
 \#\{\text{candidate windows with an $R$-step path}\}\le Cu/(R\ell),\\
 \sum_{j\text{ candidate}} U_j\le Cu/L^{0.94}.
\end{gather*}
For the correct proposal, in a candidate window without such a path,
each tile containing a hot site in block $j$ passes its test.
Indeed the fresh input is at most $h/4$, so the old contribution exceeds
$h/2$.

We cannot discard windows with long paths. Instead cut each selected
block immediately after the ring completing the first $R$-step path
since the block start or previous cut. Restart the path count there.
One ring increases the maximum path length by at most one. Each piece
therefore admits at most $R$ moves along any path, including the last ring.

For each proposal consider only the first $\lceil2uN^4+2u\rceil$ piece
starts. At each start the conditional probability of a cut is at most
$e^{-cR\ell}$ by \eqref{eq:path}. The trial bound gives at most
$Cu/(R\ell)$ cuts. Reaching the limit on starts requires at least $u$
cuts for large $N$, since at most $uN^4+1+2Cu/h$ blocks were selected.
Thus this limit does not bind. On the same trials \eqref{eq:tiles} gives
\begin{equation}\label{eq:pieces}
 \sum_{\text{selected pieces}}\sum_A Z'_A\le Cu/\ell.
\end{equation}
This uses domination by the full interval, not independence of the cut
and the displacement. All trial bounds hold simultaneously for all
proposals by the $e^{o(u)}$ count.

\subsection*{The marked current}
Group energy anew by its tile of origin at each piece start. Add each
retained bath input to the group for its injection tile. Mark every
origin tile within graph distance $R$ of a tile containing a hot site
at any time in the piece, including both endpoint states. Leave
unselected blocks unmarked. For the correct proposal the number $K$
of marked pairs of piece and tile satisfies, with $B$ the tile count,
\[
 K\le C\left[\frac{u}{L^{0.94}}+
 B\left(1+\frac uh+\frac{u}{R\ell}\right)\right]
 \le C' u/L^{0.94}.
\]
Each successful tile has boundedly many neighbors within $R$.
Charge all $B$ tiles for special blocks, candidate windows with long
paths and extra pieces from cuts. The last inequality uses
$B\le CN^{0.60}$, $R\asymp N^{0.70}$ and $L^{0.94}=N^{0.0376}$.
Each group receives at most $Cu$, counting both initial mass and fresh
input. By linearity, Lemma~\ref{lem:displacement} and \eqref{eq:pieces}
bound the absolute marked current by
\[
 Cu\left[(D+2)K+\sum_{\text{selected pieces}}\sum_A Z'_A\right]
 \le C'u^2/\ell,
\]
since $D=\lceil L^{0.85}\rceil$.

\subsection*{Removing dependence on the future}
Fix a proposal and a deterministic list of marked pairs indexed by
selected piece number and tile. Use no marks beyond the limit on starts.
The decomposition for this list is adapted. Reassign the profile at
each new piece or unselected block, using the old groups for the ring
ending a piece. The unmarked energy $Y$ follows the same linear splits
and receives fresh retained draws only at unmarked origins. Thus
$0\le Y\le X$ coordinatewise.

Count unmarked vertical transfers only when $\max_i Y_i\le h$ immediately
before the ring. This single predictable indicator multiplies every
vertical bond. The drift still vanishes since the differences of the
endpoint energies telescope around each column. Separate indicators for
different bonds need not preserve this cancellation. Jumps are at most
$2h$ in absolute value and the integrated squared rate is at most
$CI(h)$ since $Y_i\le\min(X_i,h)$ on inclusion. By \eqref{eq:cross},
the probability that this absolute current exceeds $u^2/\ell$ while
$I(h)\le Cu^3\ell^{-5}$ is at most
\[
 2\exp\{-c\min(u\ell^3,u^2/(h\ell))\}.
\]
There are at most $k=\lceil Cu/L^{0.94}\rceil$ marked entries among
$M=\lceil C'uN^5\rceil$ possible positions. The logarithm of the number
of lists satisfies the binomial bound
\[
 \log\sum_{j=0}^k\binom Mj\le k\log(eM/k)=O(u\ell/L^{0.94})=o(u).
\]
The ratio $M/k$ depends on $N$ up to constant factors, even for
arbitrarily large $u$. Take the union over lists and proposals, paying for failure
of the common occupation bound only once.

For the realized list the indicator always equals one. Every origin
feeding a hot site lies within $R$ moves and is marked. At other sites
$Y_i\le X_i\le h$, and unselected blocks have no hot sites.
Adding the marked current proves \eqref{eq:sharp}.
\end{proof}

\begin{proof}[Lower bound on the cost in Theorem~\ref{thm:order}]
Set $u=\eta\sqrt{Nt\ell}$ with $\eta>0$ fixed so small that
$C\eta^2<|b|-\varepsilon$ in \eqref{eq:sharp}. Both scale conditions
hold for large $N$ uniformly over $t\ge\tau_0N^2$. The event $E_{N,t}$
requires $|Q_y(t)|>(|b|-\varepsilon)Nt$, so the proposition applies.

For fixed update count, condition on exactly $\lfloor\Lambda t\rfloor$
Poisson rings. This is a mode by the ratio of consecutive probabilities.
Chebyshev's inequality puts at least $3/4$ of the mass within two standard
deviations of the mean. Thus conditioning costs at most
$O(\log(2+\Lambda t))=o(u)$ in the logarithm. No path estimate under
the conditioned law is needed.

Finally write $s=\sqrt{Nt\log N}$ and let $p(X(0))$ be the probability
of $E_{N,t}$ given the initial energies. For either clock we have
$\int p\,d\pi\le e^{-cs}$. Markov's inequality gives
$\pi\{p>e^{-cs/2}\}\le e^{-cs/2}$.
Exclude also the starts with maximum above $4T\log N$.
Their probability is at most $N^{-2}$. Section~2 gives
$p\ge e^{-Cs}$ on the remaining set. The total excluded probability
tends to zero uniformly since $t\ge\tau_0N^2$.
\end{proof}

\section{The variance on the diffusive time scale}

Fix $t=\tau N^2$ with $\tau>0$ and put $u=N^{4/3}$ in this section.
The Gaussian regime requires more than an upper bound on the rate of
squared transfers. We identify its integral without assuming local
equilibrium. The key is a quadratic function whose drift cancels the
random part of this rate.

\begin{lemma}\label{lem:bracket}
In stationarity, let $\langle Q_y\rangle_t$ denote the predictable
quadratic variation of the transverse current for either clock. Set
\[
 v=\tau\int_0^1[T_L+(T_R-T_L)x]^2\,dx.
\]
For each $\eta>0$,
\[
 \Prob\{|N^{-4}\langle Q_y\rangle_t-v|>\eta\}
 \le C_\eta e^{-c_\eta u}.
\]
\end{lemma}

\begin{proof}
Start with the continuous clock. Let $F_e$ be the mean square transfer
given the state and a ring on edge $e$, averaging the bath draw at a
contact. Let $w$ indicate the vertical edges. The bracket is the time
integral of $w\cdot F$.

\subsection*{Solving for the drift}
For edge weights $a$ write
\[
 a\cdot F=Z^\top C_a Z+\ell_a^\top Z+d_a,\qquad
 P_s=e^{-sA/2},\qquad B_a=\int_0^\infty P_s C_a P_s\,ds.
\]
The quadratic part of each $F_e$ is
$(Z_i^2+Z_j^2+(Z_i-Z_j)^2)/6$, with zero exterior fluctuation.
Thus $C_{\mathbf1}=2\mathrm{Id}/3+A/6$ and
$B_{\mathbf1}=2G/3+\mathrm{Id}/6$.
The positive linear map $(Ma)_e=b_e^\top B_a b_e$ has maximum row sum
at most $2/5+1/3=11/15$ by \eqref{eq:resistance}. Hence
$a=\sum_{j\ge0}M^jw$ satisfies $0\le a_e\le15/4$ and $a-Ma=w$.
Set $B=B_a$, $f=2G\ell_a$ and $D_*=Z^\top BZ+f^\top Z$.
Integrating the derivative of $P_s C_a P_s$ gives $(AB+BA)/2=C_a$.
Using the drift $-AZ/2$ and adding the quadratic jump correction gives
\begin{equation}\label{eq:corrector}
 \mathcal L D_*=-a\cdot F+d_a+(Ma)\cdot F=d_a-w\cdot F.
\end{equation}

To compute $d_a$, evaluate this identity under independent exponential
variables with means $\mu_i$. This is a test law, not a stationarity
assumption. For adjacent means $r,s$ the expected transfer square is
$g=(2r^2-rs+2s^2)/3$. In the expectation of $\mathcal L(ZZ^\top)$,
the two linear drift terms give $(r^2+s^2)/2$ at an adjacent off-diagonal
entry. The jump correction subtracts $g$, leaving $-(r-s)^2/6$.
At a diagonal entry the contribution per neighbor, including a bath,
is $g-r^2=r(s-r)+2(s-r)^2/3$. Harmonicity cancels the linear terms.
Thus at most $5N^2$ entries are nonzero and each is $O(N^{-2})$.
Since $A\le8\mathrm{Id}$ by the degree bound,
$0\le B\le(15/4)B_{\mathbf1}\le CG$ as forms. Its entries are
$O(\log N)$ by Cauchy--Schwarz. The linear drift has zero expectation.
Taking the trace pairing and using equal means on vertical bonds gives
\[
 d_a=\sum_i\mu_i^2+O(\log N),\qquad td_a/N^4\longrightarrow v.
\]

\subsection*{The two endpoint values}
We show that at a stationary time, for every $\epsilon>0$,
\begin{equation}\label{eq:endpoint}
 \Prob\{Z^\top GZ>\epsilon N^4\}\le C_\epsilon e^{-c_\epsilon u}.
\end{equation}
Split $G=\frac12\int_0^\infty P_s\,ds$ at $s_0=N^{11/6}$.
The first part has nonnegative entries bounded by those of $G$ and row
sums at most $s_0$ by the killed walk representation. Apply
\eqref{eq:linear} to each row and to the constant vector. Outside an
exception of probability $Ce^{-cu}$ its quadratic form is at most
\[
 C(N^2+u)(s_0+u\log N)=o(N^4).
\]
For the second part the multiplier is $e^{-s_0\lambda/2}/\lambda$.
On shells $m>N^{1/6}$ in the sine and periodic basis it is at most
$CN^2e^{-cN^{1/6}}$, negligible even against $\|Z\|_1^2\le CN^4$.

For a lower mode let $g$ be $N$ times its normalized eigenvector.
Run the stationary process for $S=K N^2$ with $K$ fixed. Testing $Z(r)$
against $P_{S-r}g$ cancels the drift. On the stops of
Lemma~\ref{lem:green} for this interval, retained jumps have size at most
$C_K um/N$ by the edge difference bound. Their integrated squared rate
is at most $C_K(m/N)^2(u^3+NS)\le C'_K N^2m^2$.
As in that lemma, omitted large bath draws have exponentially small
probability and their compensator is exponentially small. Apply
\eqref{eq:cross} to both signs of the real and imaginary parts at
$N^2/\log N$. The two exponents are bounded below by constant multiples
of $N^{3/2}/\log N$ and $N^{5/3}/\log^2 N$, respectively.
Both dominate $u$, so we can sum over the modes.
Initially $|g^*Z(0)|\le CN^2$ by \eqref{eq:linear}, independently of
$K$. Its contribution at time $S$ decays by $e^{-cKm^2}$.
Since there are $O(m)$ modes per shell, the remaining quadratic form
at time $S$ is at most
\[
 CN^4\sum_{m\le N^{1/6}}m^{-1}
 \left(e^{-2cKm^2}+(\log N)^{-2}\right).
\]
Choose $K$ large, then $N$ large. Stationarity gives \eqref{eq:endpoint}.
Moreover $\|\ell_a\|_\infty\le C$ by bounded means and degree, so
$f^\top Af=4\ell_a^\top G\ell_a\le CN^4$ by the row sums.
Thus $|f^\top Z|\le(f^\top Af)^{1/2}(Z^\top GZ)^{1/2}$.
Together with $B\le CG$, this controls $|D_*|$ at both endpoints at
any fixed positive multiple of $N^4$.

\subsection*{Noise in the drift identity}
For a site vector $\delta_i$ and incidence column $b$ we have
\[
 \|P_s\delta_i\|_2\le C(1+s)^{-1/2}e^{-cs/N^2},\qquad
 \|P_s b\|_2\le C(1+s)^{-1}e^{-cs/N^2}.
\]
Indeed the squared coefficients on shell $m$ are bounded individually
by $C/N^2$ and $Cm^2/N^4$, respectively. For $1\le s\le N^2$ group
the sums of $m$ and $m^3$ against $e^{-csm^2/N^2}$ in blocks of width
$\lceil N/\sqrt s\rceil$. The resulting bounds are $CN^2/s$ and
$CN^4/s^2$ since the block weights decay as a Gaussian. For $s>N^2$
extract half the exponential and sum at $N^2$. With $x=s/N^2>1$,
absorb the factors $\sqrt x$ and $x$ by reducing the exponential
decay constant. For $s<1$ use contraction.

Since $\|C_a\|\le C$, integrating the product gives
$\|Bb\|_\infty\le C$. Integrating the second bound alone gives
$\|Bb\|_2\le C\log N$. Thus $\|Bb\|_1\le CN\log N\le Cu$.
Also $|b^\top f|\le2\|Gb\|_1\|\ell_a\|_\infty\le Cu$.
By \eqref{eq:linear} we can add the stop $|b^\top BZ|>Cu$ for any
edge to those of Lemma~\ref{lem:green}. A jump changes $D_*$ by
\[
 J(2b^\top BZ+b^\top f)+J^2 b^\top Bb.
\]
The last coefficient is bounded by $\|Ma\|_\infty$. Retained jumps
therefore have size at most $Cu|J|\le C'u^2$ and integrated squared
rate at most $Cu^5$. For a discarded bath draw $x$ the size is at most
$C(u+x)^2$, so the omitted compensator again has exponentially small
size. Apply \eqref{eq:cross} to both signs at any fixed positive multiple
of $u^3=N^4$. Both exponents are at least $cu$. Now integrate
\eqref{eq:corrector} and use the endpoint estimates. This proves the
continuous assertion.

\subsection*{Fixed update count}
Condition on $n=\lfloor\Lambda t\rfloor$ rings at a probability cost
factor $O(\sqrt n)$ as in Theorem~\ref{thm:order}. Given the embedded
path, the $n+1$ spacings divided by $t$ are uniform on the simplex by
the constant ordered time density. Each has mean $1/(n+1)$ and second
moment $2/[(n+1)(n+2)]$ by integrating the density $n(1-x)^{n-1}$.
Pairwise covariances are negative by symmetry and the fixed sum.

Let $f_j$ be $w\cdot F$ or $\sum_i X_i^2$ after $j$ updates.
Write $Y$ for its time integral divided by $N^4$. Its conditional mean
and variance satisfy
\[
 m=\frac{t\sum_{j=0}^n f_j}{(n+1)N^4},\qquad
 \operatorname{Var}(Y\mid\text{path})\le
 \frac{2mt\max_j f_j}{(n+2)N^4}.
\]
Outside the site exception $\max_j f_j\le CN^2u^2$, so this variance
is $o(m)$ uniformly. Also
\[
 m=(1+O(1/n))\frac{\sum_{j<n} f_j}{\Lambda N^4}+O(u^2/N^4).
\]
For the first choice the normalized sum on the right is the discrete
bracket divided by $N^4$, since the one-step current has zero mean.
If it differs from $v$ by more than $\eta$, then $|m-v|>3\eta/4$
for large $N$. Chebyshev gives $|Y-v|>\eta/2$ with conditional probability
at least $1/2$, uniformly since $m/(|m-v|-\eta/2)^2$ is bounded there.
This transfers the continuous estimate. For the second choice the same
argument transfers an upper bound by doubling the continuous threshold.
In particular for every $d>0$ some $C_d$ satisfies
\begin{equation}\label{eq:hit-energy}
 \Prob\left\{\frac1\Lambda\sum_{j<n}\sum_i X_i(j)^2>C_d N^4\right\}
 \le C_d e^{-du},
\end{equation}
where $X(j)$ denotes the embedded state. Choose the site and occupation
exponents larger than $d+1$ before conditioning to absorb the polynomial
factor.
\end{proof}

\section{The crossover at displacement $N^{8/3}$}

Keep $t=\tau N^2$ and the stationary start. Two costs compete for a
transverse displacement of order $N^p$. A small bias distributed over
all vertical exchanges suggests the power $2p-4$. A single large bath
input followed by repeated transfers suggests $p/2$. These powers agree
at $p=8/3$.

\begin{theorem}\label{thm:crossover}
For either clock, let $N^2\ll a_N\ll N^{8/3}$, where $\ll$ here means
that the ratio tends to zero. Then $Q_y(t)/a_N$ satisfies a large
deviation principle with speed $a_N^2/N^4$ and rate $x^2/(2v)$,
with $v$ as in Lemma~\ref{lem:bracket}.
For $2<p\le3$ and $0<\varepsilon<|b|$, put
\[
 C_N(p)=-\log\Prob\{|Q_y(t)/N^p-b|<\varepsilon\}.
\]
Then
\[
 \lim_{N\to\infty}\frac{\log C_N(p)}{\log N}
 =\min(2p-4,p/2),\qquad C_N(8/3)\asymp N^{4/3}.
\]
\end{theorem}

\begin{proof}
\textbf{Below the transition.}
Write $a=a_N$, $u=N^{4/3}$, $h=a/N^4$ and $r=a^2/N^4$.
Then $hu\to0$, $r\to\infty$ and $r=o(u)$.
Stop the current when its bracket reaches $2vN^4$ or the largest
site energy exceeds $Cu$, including a possible stop at time zero.
Let $M$ denote the stopped terminal current. By Lemma~\ref{lem:bracket}
and the site bound \eqref{eq:linear}, the probability of stopping by
time $t$ is at most $C'e^{-cu}$. The bracket increases continuously
for the Poisson clock. For fixed count check the thresholds after
$k$ updates before taking step $k+1$. Include the step that triggers
the stop. The last bracket increment is at most
$C'u^2=o(N^4)$ by the bound before the update.

For fixed $\lambda\in\R$ and the continuous clock let $K(\lambda)$
be the time integral up to the stop or horizon of the rate of
$e^{\lambda hz}-1-\lambda hz$, where $z$ is a transverse increment.
For fixed count use the sum of the conditional log moments
$\log\E_j e^{\lambda hz}$ over the included steps, with $\E_j$
conditional on the past. In both cases
\[
 K(\lambda)=(\lambda^2/2+o(1))h^2\langle M\rangle,
 \qquad 0\le K(\lambda)\le C_\lambda r.
\]
Indeed $|z|\le 2Cu$ even at exit, since a transverse ring uses only
incoming energies. Taylor expansion is uniform. In discrete time the
conditional mean vanishes and $h^2\E_j z^2=o(1)$, so taking logarithms
preserves the expansion.

The density $L_\lambda=\exp(\lambda hM-K(\lambda))$ has mean one.
For fixed count this follows by iteration. In continuous time the
exponential compensator cancels the drift since the sum of mean
transverse transfers vanishes. For fixed $N$ the exponential of a
constant times the Poisson count dominates the stopped exponentials,
so localization preserves the mean. Comparison with $L_{2\lambda}$ gives
$\E L_\lambda^2\le e^{C_\lambda r}$.

Exclude early stopping and an error larger than $\eta$ in the normalized
bracket of Lemma~\ref{lem:bracket}. By Cauchy--Schwarz the contribution
of the excluded event to $\E L_\lambda e^{K(\lambda)}$ is at most
$C_\eta\exp(C_\lambda r-c_\eta u)$. The same holds without the factor
$e^{K(\lambda)}$. Elsewhere $K(\lambda)/r$ differs from $\lambda^2v/2$
by $O_\lambda(\eta)+o(1)$. Letting $\eta$ decrease to zero gives
\[
 \lim_{N\to\infty}r^{-1}\log\E e^{\lambda hM}=\lambda^2v/2.
\]
We use this identity only for the stopped current.

For $x>0$, exponential Markov at $\lambda=x/v$ gives the upper
exponent $-x^2/(2v)$ for $M/a\ge x$. The negative tail follows with
negative $\lambda$. These bounds give the upper bound for any closed
set by its distance from zero. For the lower bound fix $x\in\R$ and
weight by $e^{\lambda hM}/\E e^{\lambda hM}$ with $\lambda=x/v$.
Under this law $M/a$ concentrates at $x$. Indeed, using parameters
$\lambda\pm s$, either tail at distance $\delta$ has upper exponent
$-s\delta+vs^2/2<0$ for $0<s<2\delta/v$. Changing back inside the
interval gives lower exponent at least $-x^2/(2v)-|\lambda|\delta$.
Shrink the interval inside any given open neighborhood of $x$.
Both bounds transfer to $Q_y(t)$ since the probability of a difference
decays faster than $e^{-Ar}$ for every fixed $A$.
In particular, for $2<p<8/3$ the interval and its closure have the
same rate infimum, so
$C_N(p)\sim (|b|-\varepsilon)^2 N^{2p-4}/(2v)$.

\medskip\noindent\textbf{At and above the transition.}
For $8/3\le p\le3$ apply \eqref{eq:rough} with parameter $N^{p/2}$
and threshold $(|b|-\varepsilon)N^p$. Both exponents have order
$N^{p/2}$, and $N^2t\le\tau N^{3p/2}$. Conditioning on the Poisson
mode costs only $O(\log N)$ in the logarithm. Thus $C_N(p)\ge cN^{p/2}$.

For $p>8/3$ repeat the final transfers of Section~\ref{sec:produce}
with $a=|b|N^p$. The reserve fits since $m+1=o(\Lambda t)$.
The preceding transverse current has standard deviation $O(N^2)=o(a)$,
and the old column contributes an expected absolute error at most
$mNT=o(a)$ since $H=a/m\gg N$. Choose $3\delta|b|<\varepsilon/2$.
The construction gives $C_N(p)\le CN^{p/2}\sqrt{\log N}$ for either
clock. This proves the power, not a matching logarithmic factor for
$8/3<p<3$.

\medskip\noindent\textbf{A distributed bias at equality.}
Return to $u=N^{4/3}$. At each vertical ring give the fraction $s$
sent to the positive endpoint density $1+\theta(2s-1)$ on $[0,1]$,
where $\theta=C_0\operatorname{sign}(b)/u$. This density lies between
zero and two for large $N$. Its mean share is $1/2+\theta/6$.
Each site belongs to two vertical bonds, so the drift becomes
$\theta\sum_i X_i/3$ per unit time, or this quantity divided by
$\Lambda$ per choice. End the bias, not the process, when the accumulated
drift reaches or passes $bu^2$ in the intended direction.

Let $L$ be the likelihood ratio of the biased law to the original law.
Given the schedule of times and edges, the previous marks determine
whether the bias remains active. Under the original law the next
fraction is still uniform. Thus successive likelihood factors have
conditional mean one and second moment at most $1+\theta^2/3$.
For the continuous clock the vertical count has Poisson mean $\tau N^4$.
For fixed count there are at most $\lfloor\Lambda t\rfloor$ factors.
Consequently $\E L^2\le e^{Du}$ for a constant $D$ depending on $C_0$
and $\tau$.

Under the original law the total energy stays between $cN^2$ and $CN^2$
except with probability $Ce^{-c'N^2}$. Apply exponential Markov with
both signs to the lower and upper product comparisons and sum over
embedded states. Choose $C_0>3|b|/(c\tau)$, then fix $D$.
By Cauchy--Schwarz the same energy bounds hold with probability tending
to one under the bias. Thus the drift reaches its target, with overshoot
at most $C|\theta|N^2/\Lambda$ for fixed count and none in continuous time.

Now choose $d>D+2$ in \eqref{eq:green}, \eqref{eq:hit-energy} and
the site bound. Under the bias, with probability tending to one, the
maximum energy stays below $C_du$ and the integrated sum of squares
stays below $A_dN^4$. For fixed count use the predictable sum divided
by $\Lambda$. This order of choices ensures that Cauchy--Schwarz absorbs
the likelihood ratio.

Stop the current minus its accumulated drift separately at either of
these last two thresholds. Again check after $k$ steps using the
occupation sum over $j<k$ for fixed count. The stopped martingale's
second moment is $O_d(N^4+u^2)$:
the density bound doubles at most the original squared jump rate,
and the last discrete summand is $O_d(u^2)$ by the pre-update site bound.
This second moment is $o(u^4)$. Thus the required window has biased
probability tending to one. Cauchy--Schwarz gives original probability
at least $(1-o(1))e^{-Du}$. This proves the critical upper cost bound.
\end{proof}

\section{Which currents have zero cost on a fixed graph?}

Consider a finite connected undirected graph with at least one bath.
Edges join distinct vertices. Parallel edges count separately and
two parallel edges form a cycle.
Each internal edge and each bath contact has its own positive Poisson
rate. Internal splits are uniform. At each contact use either the split
rule of Section~1 or complete replacement by an independent exponential
draw. All bath temperatures are positive. Orient internal edges arbitrarily
and contacts into the graph. Write $Q(t)$ for the vector of signed
transfers, including net gains at contacts. Start in stationarity and
put $q=\E Q(1)$. A circulation has zero contact entries and zero
divergence at each vertex.

\begin{theorem}\label{thm:cycles}
For every nonzero circulation $z$ and $0<\epsilon<|z|$,
\[
 -\log\Prob\{|Q(t)/t-q-z|<\epsilon\}\asymp\sqrt t
 \qquad(t\to\infty).
\]
For weights $w$ put $J=w\cdot Q$. If the signed sum of $w$ around
every internal cycle vanishes, then for each $\epsilon>0$,
\[
 \Prob\{|J(t)/t-w\cdot q|>\epsilon\}\le Ce^{-ct}.
\]
In this case $J(t)$ has exponential moments near zero. Otherwise, for
each $b\ne0$ and $0<\epsilon<|b|$,
\[
 -\log\Prob\{|J(t)/t-w\cdot q-b|<\epsilon\}\asymp\sqrt t,
\]
and $\E e^{\lambda J(t)}=\infty$ for every $t>0$ and real $\lambda\ne0$.
\end{theorem}

\begin{proof}
\textbf{A bound for every projection.}
Use the embedded chain, choosing each edge or contact in proportion to
its rate. Let $P$ be the mean linear part of one energy update.
Its columns have sums at most one. From each vertex a prescribed finite
sequence can carry a positive expected fraction to a contact and lose it.
Taking the maximum sequence length gives $\|P^k\|_1<1$ for some $k$,
where the norm is the maximum column sum. Thus every $k$ steps contract
the expected sum of absolute differences under the common updates.
The stationary construction
of Section~\ref{sec:produce} therefore applies. Complete replacement
also preserves the product law at equal temperatures and is monotone.
In particular the total energy $S$ has an exponential tail.

Let $Y$ be the weighted transfer on one update, with stationary mean $y$.
Its conditional expectation is affine in the incoming state $X$, with
linear coefficient $d$. Put
\[
 p=(\mathrm{Id}-P^\top)^{-1}d,\qquad
 r=(\mathrm{Id}-P^\top)^{-1}\mathbf1.
\]
Then $r\ge0$ by the geometric series. Both
\[
 U=Y-y+p\cdot\Delta X,\qquad V=S-\E S+r\cdot\Delta X
\]
have conditional mean zero. The linear terms cancel by construction
and the constants cancel by stationarity. Orthogonality of successive
$U$ and the bounded second moment of the endpoint potential give
mean square convergence of the average transfer to $y$. With total rate
$\Lambda$ the independent Poisson count gives $w\cdot q=\Lambda y$ and
the same convergence of $J(t)/t$ to this value.

For $D=U$ or $V$ we have $|D|\le C(1+S+B)$ with $B$ an independent
exponential dominating the bath draw. Thus for $|\lambda|(1+S)\le c$
with $c$ small,
\[
 \E(e^{\lambda D}\mid X)\le\exp(C'\lambda^2(1+S^2)).
\]
Indeed the Taylor remainder is at most
$\lambda^2D^2e^{|\lambda D|}/2$, and $B$ has a finite second moment
even with a sufficiently small exponential weight.

Stop at $n$ updates, the first state with $S>\sqrt n$, or immediately
after the sum of incoming $S$ exceeds $An$, whichever comes first.
The maximum exception costs at most $(n+1)Ce^{-c\sqrt n}$ in probability.
The stopped sum of $1+S^2$ is at most $n+\sqrt n(An+\sqrt n)$.
If the running sum crosses without the maximum exception, the sum of
$V$ exceeds $(A-\E S)n-\|r\|_\infty\sqrt n$ by telescoping.
Fix $A>\E S+1$. Iterating the conditional bound at
$\lambda=\eta/\sqrt n$ costs at most $C'(A+2)\eta^2\sqrt n$ in the
exponent. Taking $\eta$ small gives crossing probability $Ce^{-c\sqrt n}$.
Repeat with $\pm U$ for any fixed linear threshold, reducing $\eta$
as needed. The endpoint error is at most $2\|p\|_\infty\sqrt n$ off
the maximum exception. This proves concentration at speed $\sqrt n$.

\medskip\noindent\textbf{When every cycle sum vanishes.}
Integrate the weights along paths from a root. The cycle condition
makes the resulting potential independent of path, so each internal
weight equals the head potential minus the tail potential. Follow the
shares of each input separately. Their weighted internal transfer equals
the final potential of surviving mass plus the exit potential of lost
mass minus the initial potential, each weighted by the corresponding
mass. Contact weights charge each injected or removed share only once
in each direction. Thus on any segment the absolute net contribution
is bounded by a constant times the mass present initially or supplied
during the segment. The stationary tail and the compound Poisson supply
give the claimed exponential moments.

Discard initial mass and count each new input only through the next
$l$ updates or the horizon, whichever comes first. The absolute error
is at most $C$ times the initial mass plus $C$ times the sum of masses
surviving $l$ updates for inputs old enough. Each survivor has mean at
most $T\|P^l\|_1$, with $T$ the largest bath temperature. Each survivor
and each absolute truncated contribution is bounded by a constant times
the original draw. Take zero input at internal updates.

Fix $l$ so the expected survivor error is below one eighth of the desired
linear threshold. Within each residue class modulo $l+1$ the input
windows are disjoint, so their contributions are independent. The same
holds for survivors. For either centered variable the conditional Taylor
bound above now holds with a constant in place of $1+S^2$, by the
exponential draw bound. A small fixed tilt of each sign gives exponential
tails at any fixed linear threshold in each class. Sum over the finitely
many classes. The initial mass has bounded mean and an exponential tail.
The triangle inequality, including the difference of expectations,
gives concentration about $ny$ at speed $n$.

For both concentration bounds restrict the count to
$|n-\Lambda t|\le\delta t$, with $\delta<\Lambda/2$ and
$\delta|y|<\epsilon/2$. The Poisson exponential moment bounds the
excluded probability by $Ce^{-ct}$. This transfers both bounds to time
$t$. In particular projection on $z/|z|$ gives the lower cost bound
for the vector ball.

\medskip\noindent\textbf{Producing a circulation.}
Orient the nonzero entries of $z$ positively. Following positive edges
must produce a directed simple cycle by balance. Subtract its smallest
weight along that cycle. Balance persists and the support shrinks.
Iteration writes $z$ as a finite sum of signed cycle vectors with
positive coefficients $\alpha$.

Put $H=\sqrt t$. For each cycle prescribe an injection, a path from
the contact to the cycle, $\lfloor\alpha H\rfloor$ laps, the return
path and a discharge at the contact. Reserve one terminal time unit
per prescribed update, a total of $O(H)$ units. Before this reserve
require the current to lie within $\epsilon t/3$ of $tq$ and total
energy below a sufficiently large fixed constant. The mean square
limit and stationary tails bound this joint probability away from zero.

Require only the prescribed ring in each slot. Take the injection draw
in $[H,(1+\gamma)H]$ and the discharge draw at most one. At split
contacts retain at least $1-\gamma$ of the pool at injection and at most
$\gamma$ at discharge. At each move leave at most a fraction $\gamma$
behind. The fixed positive rates and uniform splits give total cost
$O_\gamma(H)$ for these requirements, including the finitely many draws.

For $0<\gamma<1$ each injection adds at most $2H$ and each discharge
adds at most one. Their number is fixed, so total mass never exceeds
$CH$ uniformly in $\gamma$ under either contact rule.
Each departure leaves at most $C\gamma H$ at its vertex. After return
and discharge every visited vertex holds at most $C\gamma H+1$ by its
last departure or discharge. Untouched vertices keep their previous
bound. Thus each injection starts with residual mass $O(\gamma H+1)$.
During the laps all vertices except the moving one together hold
$O(\gamma H+1)$ because the graph is fixed. Each net forward transfer
is $H+O(\gamma H+1)$. The paths and contacts contribute only $O(H)$.
The reserve therefore produces $tz$ with error $O(\gamma t+H)$.
Choose $\gamma$ small before taking $t$ large. This gives the vector
upper cost bound. Scaling a cycle with nonzero weight sum to have
projection $b$ places a sufficiently small vector ball inside the scalar
window, which proves the scalar bound.

Finally fix $t>0$ and orient a cycle to give a positive sum for
$\lambda w$. Require a bounded start, one injection, the approach and
$m$ laps only. Divide $[0,t]$ into equal slots for these updates.
For fixed $m$ the clock and fraction restrictions have positive probability
independent of the injection draw $B$. The preceding residue estimate
with $B$ in place of $H$ gives
$\lambda J(t)\ge(cm-C)B-C_m$ for $B\ge1$. Indeed the error per lap
is $O(\gamma B+1)$, so a fixed small $\gamma$ preserves a positive
coefficient $c$. The approach and injection cost at most $C(B+1)$
independently of $m$. Choose $m$ with $cm-C$ above the inverse bath
temperature and integrate over $B$. The moment diverges.
\end{proof}

\section{The smooth current action in a slab}

We now ask a separate question about the action of macroscopic
fluctuation theory \cite{MFT,WAP}. We do not assume that its infimum
gives a microscopic large deviation rate. A moving concentration can
carry the transverse current even within the class of smooth fields.

Let $\Omega=[0,1]\times(\R/\Z)^{d-1}$, $d\ge1$, with longitudinal
coordinate $x$. Smooth means $C^\infty$ up to the boundary, including
the time endpoints, with smooth matching for periodic fields.
Take smooth fields $\rho>0,j$ with
$\partial_s\rho+\operatorname{div}j=0$ and boundary densities $T_L,T_R$.
Prescribe the space-time average $\langle j\rangle=(q,b)$, with
$b\in\R^{d-1}$. We impose no pointwise boundary flux. Write
\[
 \langle f\rangle=\frac1t\int_0^t\int_\Omega f\,dz\,ds,
 \qquad A_t=\left\langle\frac{|j+\nabla\rho/2|^2}{2\rho^2}\right\rangle.
\]
Let $U$ interpolate the bath values linearly. Denote the infimum of
$A_t$ starting at $U$ by $I_t(q,b)$, with free terminal density.
Let $I_{\rm stat}$ denote the infimum over stationary fields with no
prescribed initial profile. Define
\[
 B(q)=\min_{r>0,\ r(0)=T_L,\ r(1)=T_R}
 \int_0^1\frac{(q+r'/2)^2}{2r^2}\,dx.
\]

\begin{theorem}\label{thm:slab}
For all $q,b$, $\lim_{t\to\infty}I_t(q,b)=B(q)$, also if the final
density must equal $U$. For periodic fields with free initial profile
the infimum is $B(q)$ at every period. For $b=0$ stationary fields
attain $B(q)$. For $b\ne0$,
\[
 I_{\rm stat}(q,b)>B(q)\quad(d=2,3),\qquad
 I_{\rm stat}(q,b)=B(q)\quad(d\ge4).
\]
For $b\ne0$ no periodic field attains $B(q)$.
\end{theorem}

Goel \cite[Theorem~2(4)]{Goel} obtains the one-dimensional cost per unit
area for a three-dimensional tube with insulating walls and reservoirs at
both ends. He prescribes only the mean axial current. Here the transverse
directions are periodic and we prescribe the transverse current as well.

\textbf{What follows from mixing.}
The upper bound $\limsup_{t\to\infty} I_t(q,b)\le B(q)$ follows from
the convexification argument of Bertini et al.\ \cite[(4.6)--(4.7)]{Field}.
Here is its smooth version. Take the minimizer $r$ constructed below.
Choose smooth cutoffs $\phi,\psi$ supported in $(0,1)$ with
$\phi\ge0$, $\int\phi=1$, $0\le\psi\le1$ and $\psi=1$ on the support of $\phi$.
For $0<\alpha<1$ mix the two density-current pairs
\[
 (r,(q,0)),\qquad (r\alpha^{-\psi},(q,\phi b/\alpha))
\]
with weights $1-\alpha,\alpha$. Both currents have zero divergence.
The second cost is $O(1+\log^2(1/\alpha))$: the transverse current
divided by the density stays bounded, and the logarithmic derivative
of the density grows at most logarithmically.

Spend these fractions of $t-4$ at the two profiles. For each visit,
interpolate smoothly from $U$ and back in one unit of time each way,
with flat ends. Add $-\int_0^x\partial_s\rho(s,y)\,dy$ to $q$.
This enforces continuity and integrates to zero in time.
On the second plateau multiply the transverse current by a smooth
cutoff that vanishes near the ends and equals one outside unit end strips.
Normalize its integral to $\alpha t$ to give the exact mean $b$.
For fixed $\alpha$ the normalization factor tends to one and the
transitions cost $O_\alpha(1)$ before division by $t$.
Thus the action tends to the weighted cost. Letting $\alpha\downarrow0$
gives the bound, even with final density $U$.
At the Fourier current $r=U$ gives zero.

The stationary comparison in Theorem~\ref{thm:slab} concerns a different restriction.
In dimensions two and three, even allowing stationary fields
to vary in every coordinate does not recover the periodic infimum
for $b\ne0$. In dimensions four and higher stationarity alone gives
the right infimum. At the Fourier current the restriction to profiles
depending only on $x$ still gives a positive cost by \eqref{eq:weak}
applied to a nonzero component.

The proof below adds the matching lower bound through an identity
for the excess action. We compare periodic and stationary fields at the
same pair of currents and determine when the periodic infimum is attained.

\begin{proof}
\textbf{The longitudinal minimizer.}
Choose $k> -\pi^2$ so that the solution of $r''=kr$ with the bath
values satisfies $r'^2-kr^2=4q^2$. To see existence, for $k<0$ set
$h=\sqrt{-k}$ and use
\[
 r(x)=\frac{T_L\sin(h(1-x))+T_R\sin(hx)}{\sin h}.
\]
For $k>0$ use $\sinh$ and $h=\sqrt k$, and at zero use $U$.
These profiles are positive. The conserved quantity varies continuously
and diverges as $k\downarrow-\pi^2$ since
$r'(0)=h(T_R-T_L\cos h)/\sin h$ there. At $k=\log^2(T_R/T_L)$
exponential interpolation gives zero. This covers every $q$.

Set $w=\log r$. Then $w''=-4q^2/r^2$. In the defining integral for
$B(q)$ the cross term $-q(1/r)'/2$ depends only on the endpoints after
integration. The other terms are $q^2e^{-2w}/2+w'^2/8$.
Their tangent inequality at $w$ integrates to the minimum bound since
the linear variation vanishes by the equation and fixed endpoints.
Strict convexity in the derivative gives uniqueness.

\medskip\noindent\textbf{An identity for the excess action.}
We need a function $a(x)$ with $\max|a|<1/2$ such that
\[
 a'-aw'=q/r,\qquad w'/4+aq/r=\text{constant}.
\]
For $q=0$ take $a=0$. Otherwise put $a=\alpha r-r'/(4q)$.
The two identities follow from the conserved quantity, with constant
$\alpha q$. For $k<0$ take $\alpha=0$, since $|r'|<2|q|$.
For $k>0$ the derivative never vanishes. Take
$\alpha=\operatorname{sign}(r')\sqrt k/(4q)$, giving
$|a|=|q|/(|r'|+\sqrt k\,r)<1/2$.
For $k=0$, choose $\alpha$ with the sign of $r'/q$ and
$0<|\alpha|<1/(2\max r)$. This last choice gives strict inequality
even at the Fourier current.

Let $L$ interpolate the endpoint values of $(a-1/2)/r$ linearly.
Set $u=\log\rho$ and $v=u-w$. Put
\[
 H=j/\rho-(q/r)e_x+a\nabla v,
 \qquad F=\int_\Omega[(a-1/2)u-L\rho] \,dz.
\]
Both $a-1/2$ and $L$ are uniformly negative, so $F$ is bounded below.
We claim that
\begin{equation}\label{eq:excess}
 A_t-B(q)=\frac{F(t)-F(0)}t+
 \left\langle\frac{|H|^2}2+\frac{1-4a^2}8|\nabla v|^2\right\rangle.
\end{equation}
Indeed $H=j/\rho+a\nabla u-\nabla a$. Subtracting $|H|^2/2$
from the action density leaves
\[
 j\cdot\nabla[(a-1/2)/\rho]+P(\nabla u),\qquad
 P(p)=|p|^2/8-|\nabla a-ap|^2/2.
\]
Subtract $L$ inside the gradient. The test now vanishes at both ends,
so the spatial integral of this term equals $dF/ds$ by continuity.
The removed term averages to $qL'$. The derivative of $P$ at $\nabla w$
is the constant vector $(w'/4+aq/r)e_x$. Its pairing with $\nabla v$
integrates to zero. The quadratic remainder is $(1-4a^2)|\nabla v|^2/8$.
Evaluating the constant terms at $(r,qe_x)$ proves \eqref{eq:excess}.
This gives the long-time lower bound from $U$ and the periodic lower
bound at each period. Periodic equality forces $v=0$ by the boundary
values, then $j=qe_x$.

\medskip\noindent\textbf{A moving concentration.}
We use the moving concentration idea of Heydecker \cite[Section~4]{Heydecker}.
Compare Goel's periodic droplets \cite[Theorem~2(3)]{Goel}. Here the
concentration must also preserve the bath values and the mean longitudinal current.
Here the construction returns to the nonconstant background $r$ and
gives the exact prescribed integral. Fix a period $t$. Begin with
$(r,qe_x)$ and use disjoint open time intervals for the nonzero
components $b_i$. For one component choose a large integer $n$ and
mass $m=t|b_i|/n$. Let $g$ be the radial unit mass bump proportional to
$\exp(-1/(1-|z|^2))$ on the unit ball, zero outside. Add the density
\[
 f=mR^{-d}g((z-c)/R)
\]
in a torus chart centered at $c$ with $x$ coordinate $1/2$.
Introduce it at fixed radius $R_0<1/8$ and fixed center by a smooth
cutoff over a fixed time. Undo this step at the end. In both stages
use additional current $-e_x\int_0^x\partial_s f(s,\xi,y)\,d\xi$,
where $y$ denotes all periodic coordinates. These currents cancel in
the time integral. Their squared norms and those of $\nabla f$ are
$O(m^2)$ during these stages.

Between the two stages shrink $R$ to $m^2$, move the center through
$n$ turns in direction $\operatorname{sign}(b_i)e_i$ along the chosen
circle, and expand back. Give each of these three stages duration
$\delta=\sqrt m$. Use a fixed smooth increasing cutoff flat at both
ends, rescaled to each stage. With the displacement from $c$ taken in
the moving chart, the additional current
\[
 J=f\,[c'+(R'/R)(z-c)]
\]
satisfies continuity by differentiation. Reflection symmetry cancels
the radial part in the spatial integral. Translation contributes exactly
$tb_i$ in the chosen coordinate. The joins are smooth and the fields
are periodic in time.

During resizing, $|R'|\le C/\delta$. Using both $f/(r+f)\le1$ and
$f/(r+f)\le Cf$ gives
\[
 \int_\Omega |J/(r+f)|^2\,dz
 \le C R'^2\min(R^d,m^2/R^d)\le Cm R'^2.
\]
During translation the bound is $Cm^{2d}n^2/\delta^2$ by support volume.
Both time integrals vanish as $n\to\infty$ since $d\ge2$.
For $s_*=(1-|(z-c)/R|^2)^{-1}$ inside the support,
\[
 \frac{|\nabla f|}{r+f}\le CR^{-1}s_*^2\min(1,CmR^{-d}e^{-s_*}).
\]
Above $s_*=2+2\log_+(Cm/R^d)$ the minimum is at most $e^{-s_*/2}$,
where $\log_+ x=\max(0,\log x)$. Below that threshold use one.
The spatial squared norm is at most
$CR^{d-2}(1+\log_+(Cm/R^d))^4$. Its time integral vanishes even
for $d=2$ since $R\ge m^2$ and the three stages last $3\sqrt m$.
The denominator $r+f$ cannot increase the background norm relative
to $r$. The triangle inequality now gives the periodic upper bound.

For $t>2$ connect $U$ to $r$ in unit time by a flat smooth convex
interpolation and reverse it at the end. Add to $qe_x$ the same
integrated derivative correction as above, now for the interpolated
density. The two corrections cancel and cost $O(1)$ before division
by $t$. Prescribe the entire transverse integral $tb$ in the middle
period. Take $n\to\infty$ first, then $t\to\infty$. For $d=1$ or
$b=0$ no moving concentrations are needed.

\medskip\noindent\textbf{Stationary fields.}
For $d\ge4$ choose disjoint tubes along the required circles at distinct
interior $x$ values. In a tube of cross section dimension $D=d-1$,
with centered cross section coordinate $\zeta$, choose $D/2<\alpha<D$.
The upper restriction ensures that the added mass $R^{D-\alpha}$ also vanishes. Add
\[
 b_i R^{-D}g(\zeta/R)e_i\quad\text{to the current},\qquad
 R^{-\alpha}g(\zeta/R)\quad\text{to the density}.
\]
Use the unit mass bump in dimension $D$. The added current has zero
divergence and mean $b_i e_i$. Dividing by the new density gives a
squared norm $O(R^{2\alpha-D})$. The preceding gradient estimate in
dimension $D$ gives $O(R^{D-2}(1+|\log R|)^4)$. Both vanish as
$R\downarrow0$.

For $d=2,3$ let $E=A_t-B(q)$ for stationary fields. By \eqref{eq:excess},
\[
 \|\nabla v\|_2+\|j/\rho-(q/r)e_x\|_2\le C\sqrt E.
\]
Suppose $E\le1$. Fix a transverse coordinate $y$. On each slice of
constant $y$ put $h=e^v-1$. It vanishes at $x=0$.
All bounds below are uniform over these fields for fixed $q$, bath
values and dimension. In slice dimension
one or two the slice norms satisfy
\[
 \|h\|_2\le C\|\nabla_{\rm slice}h\|_1
 \le C(1+\|h\|_2)\|\nabla_{\rm slice}v\|_2.
\]
In dimension one integrate from zero. In dimension two bound $|h|$
by the integral of $|\partial_x h|$ along $x$, and also by the integral
of $|h|+|\partial_\zeta h|$ along the other unit coordinate $\zeta$.
Multiply and integrate the two bounds, using the first to control
$\|h\|_1$. The second inequality follows from $\nabla h=(1+h)\nabla v$.

On slices with gradient norm at most $1/(2C)$ absorb the term containing
$\|h\|_2$. The exceptional set $S$ of $y$ values has measure $O(E)$.
On the union of good slices $\|\rho-r\|_2=O(\sqrt E)$, so $\|\rho\|_2=O(1)$.
Hence the integral of $j_y$ there is $O(\sqrt E)$ by Cauchy--Schwarz.
To control the other slices, take a periodic primitive $\psi$ of
$\mathbf1_S-|S|$ with $\|\psi\|_\infty\le2|S|$. Test the stationary
divergence equation against $\psi(1-e^{-v})$, zero at both baths.
Integrate by parts in each coordinate, using absolute continuity in $y$.
This gives
\[
 \int_{y\in S}j_y\,dz-|S|b_i
 =\int_\Omega \psi' r j_y/\rho\,dz
 -\int_\Omega \psi r(j/\rho)\cdot\nabla v\,dz=O(E).
\]
Indeed $\|\psi'\|_2=O(\sqrt E)$ and $\|j_y/\rho\|_2=O(\sqrt E)$.
The second integral is $O(E^{3/2})$ since $\|\psi\|_\infty=O(E)$,
$\|j/\rho\|_2=O(1)$ and $\|\nabla v\|_2=O(\sqrt E)$.
Thus $(1-|S|)b_i=O(\sqrt E)$, which precludes $E\to0$ for fixed
nonzero $b$. This completes the proof.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs, and the
text. The author accepts full responsibility for all mathematical claims
and proofs.


\clearpage
\begin{thebibliography}{99}
\bibitem{BC} G. Barraquand and F. Casini, \emph{Convergence of the KMP
model to the KPZ equation}, arXiv:2507.19222v3.
\bibitem{Field} L. Bertini, A. De Sole, D. Gabrielli, G. Jona-Lasinio
and C. Landim, \emph{Non equilibrium current fluctuations in stochastic
lattice gases}, arXiv:cond-mat/0506664.
\bibitem{MFT} L. Bertini, A. De Sole, D. Gabrielli, G. Jona-Lasinio
and C. Landim, \emph{Macroscopic fluctuation theory}, Rev. Mod. Phys.
\textbf{87} (2015), 593--636, arXiv:1404.6466.
\bibitem{BD} T. Bodineau and B. Derrida, \emph{Current fluctuations in
non-equilibrium diffusive systems: an additivity principle}, arXiv:cond-mat/0402305.
\bibitem{GHT} P. L. Garrido, P. I. Hurtado and N. Tiz\'on-Escamilla,
\emph{Infinite family of universal profiles for heat current statistics in
Fourier's law}, arXiv:1810.10778 (2018).
\bibitem{Goel} D. Goel, \emph{Bodineau and Derrida's (2004) additivity
principle holds for 3D KMP heat flow between reservoirs but fails in
periodic tubes}, Zenodo (2026), doi:10.5281/zenodo.25746690.
\bibitem{Heydecker} D. Heydecker, \emph{Pathological large deviations
of the KMP process in dimension $d\ge2$}, arXiv:2605.26652.
\bibitem{Bath} P. I. Hurtado, C. P. Espigares, J. J. del Pozo and
P. L. Garrido, \emph{Thermodynamics of currents in nonequilibrium
diffusive systems: theory and simulation}, arXiv:1312.1246.
\bibitem{KMP} C. Kipnis, C. Marchioro and E. Presutti,
\emph{Heat flow in an exactly solvable model}, J. Stat. Phys.
\textbf{27} (1982), 65--74.
\bibitem{WAP} C. P\'erez-Espigares, P. L. Garrido and P. I. Hurtado,
\emph{Weak additivity principle for current statistics in $d$ dimensions},
Phys. Rev. E \textbf{93} (2016), 040103(R), arXiv:1511.08373.
\bibitem{Stab} O. Shpielberg and E. Akkermans, \emph{Le Chatelier
principle for out of equilibrium and boundary driven systems: application
to dynamical phase transitions}, arXiv:1510.05254.
\bibitem{Driven} N. Tiz\'on-Escamilla, C. P\'erez-Espigares, P. L. Garrido
and P. I. Hurtado, \emph{Order and symmetry-breaking in the fluctuations
of driven systems}, arXiv:1606.07507.
\bibitem{ZM} L. Zarfaty and B. Meerson, \emph{Statistics of large currents
in the Kipnis--Marchioro--Presutti model in a ring geometry}, arXiv:1512.02419.
\end{thebibliography}
\end{document}